%% file: main.tex
\input{_0_vars}

\documentclass[11pt]{article}
\usepackage[numbers]{natbib}

\usepackage{amsmath}
\usepackage{longtable}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage{algorithm}
\usepackage{subfig}
\usepackage{algpseudocode}
\usepackage{graphicx}
\usepackage{grffile}
\usepackage{wrapfig,epsfig}
\usepackage{url}
\usepackage{xcolor}
\usepackage{epstopdf}

\usepackage{bbm}
\usepackage{dsfont}

\allowdisplaybreaks

\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{hyperref}  
\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue} 
\usetikzlibrary{arrows,shapes.geometric}
\usepackage[margin=1in]{geometry}

\graphicspath{{./figs/}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{fact}[theorem]{Fact}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{problem}[theorem]{Problem}

\input{_1_maths}

\begin{document}

\date{October 12, 2026}
\title{\paperTitle}
\author{\paperAuthor}

\begin{titlepage}
  \maketitle
  \begin{abstract}
    \input{00_abstract}

  \end{abstract}
  \thispagestyle{empty}
\end{titlepage}
 
\newpage

\input{_2_body}

\bibliographystyle{alpha}
\bibliography{ref}

\input{_3_app}

\end{document}

%% file: _0_vars.tex
\def\paperTitle{Faster Asymmetric Rectangular Matrix Multiplication}

\def\paperAuthor{
 Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The author would like to thank Eleanor M. Song for very helpful discussions.}
}

%% file: _1_maths.tex
\usepackage{makecell}
\usepackage{minted}

\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Tmat}{{\cal T}_{\mathrm{mat}}}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\definecolor{myred}{rgb}{0,0,0}

%% file: 00_abstract.tex
For every fixed field $F$ and all real numbers $a\ge b\ge c\ge0$, we prove that the rectangular matrix multiplication exponent $\omega_F(a,b,c)$ matches the lower bound $a+b$ when $c(a+b)\le ab$ and is at most $\frac{(ab+bc+ca)^2}{4abc}$ otherwise. The best previous bound $
\omega(a,b,c)\le
\begin{cases}
a+b, & b\ge 2c,\\
a+b+\frac{(2c-b)^2}{4(a+c-b)}, & b<2c.
\end{cases}
$, which is due to~\cite{u26_v1} and it works $\mathbb{C}$. We improve the \cite{u26_v1} in the two directions, first our bound is better, and second our bound works every fixed field.

In particular, we derive closed-form upper bounds on $\omega_F(1,a,1)$ and $\omega_F(1,a,2)$ for every $a\ge0$. These bounds yield $\alpha\ge1/2$ for the classical dual exponent, $\wt\alpha\ge2/3$ for the asymmetric dual exponent, $\omega_F(1,1,2)\le25/8$, and $\mu=1/2$ for the classical balancing parameter.

We give four applications of our bounds: dynamic third-order tensor contractions, dynamic fourth-order tensor contractions, projection-matrix maintenance in linear programming, and batched matrix products in semidefinite programming.

%% file: _2_body.tex
\input{01_intro}

\input{03_preli}

\input{30_proof}

%% file: 01_intro.tex
\section{Introduction}
Matrix multiplication is a basic operation in linear algebra and algorithm design. Strassen's algorithm~\cite{s69} established a subcubic arithmetic complexity bound. Foundational developments include Sch{\"o}nhage's asymptotic sum inequality~\cite{s81}, Strassen's laser method~\cite{s86}, and the Coppersmith--Winograd construction~\cite{cw90}. Subsequent refinements improved the square exponent~\cite{v12,ds13,l14,av21,dwz23,wxxz24,adw+25}. We define $\omega$ as the infimum of the real numbers $c$ such that, for every fixed $\epsilon>0$, two $n\times n$ matrices can be multiplied using $O(n^{c+\epsilon})$ arithmetic operations over the underlying field. The infimum need not be attained by an algorithm with complexity $O(n^\omega)$.

The conjecture $\omega=2$ asked whether $O(n^{2+\epsilon})$ arithmetic operations suffice for every fixed $\epsilon>0$. Existing barrier results restrict the exponents obtainable by particular tensor methods~\cite{afl15,aw18_itcs,cvz21,a21,aw18_focs,bcc+17_sets,asu13,bcc+17_group}. For the classical dual exponent, the methods based on big Coppersmith--Winograd tensors analyzed in~\cite{cglz25} have a barrier of $0.6218$. These barriers apply to the methods under consideration; they do not give lower bounds on the unrestricted matrix multiplication exponents. For a comprehensive exposition of Strassen's theory of asymptotic spectra and its applications to matrix multiplication, see the survey by Wigderson and Zuiddam~\cite{wz22}.

For nonnegative real numbers $b,a,c$, let $\omega(b,a,c)$ denote the exponent for multiplying an $n^b\times n^a$ matrix by an $n^a\times n^c$ matrix, with dimensions rounded to integers and an arbitrarily small positive additive term in the exponent, as specified in Definition~\ref{def:omega_function}. In the square case, $\omega:=\omega(1,1,1)$. The bound $\omega<2.371339$ was obtained in~\cite{adw+25}. Dupont et al.~\cite{dek+26} improved this to $\omega<2.371177$ by optimizing the combination-loss analysis with modern numerical methods and {AlphaEvolve}.  OpenAI obtained an exponent below $2.258$ for complex matrix multiplication and improved rectangular bounds~\cite{o26a}. It also developed staggered extraction for exact matrix multiplication over every field~\cite{o26b}. Subsequently, OpenAI proved $\omega_{\mathbb C}\le9/4$~\cite{o26}; Zuiddam extended this bound to every field~\cite{z26}. \cite{u26_v1} further improves the rectangular matrix multiplication by OpenAI~\cite{o26a}. The classical rectangular family is $\omega(1,a,1)$, and its dual exponent is
\[
 \alpha:=\sup\{a\ge0:\omega(1,a,1)=2\}.
\]
Early work on rectangular matrix multiplication includes Coppersmith~\cite{c82,c97}, Lotti and Romani~\cite{lr83}, Huang and Pan~\cite{hp98}, and Ke et al.~\cite{kzhp08}. Le Gall~\cite{l12} and Le Gall and Urrutia~\cite{lu18} obtained further improvements using Coppersmith--Winograd constructions. More recent bounds use combination-loss analysis~\cite{l24,wxxz24}.
The bound $\alpha\ge0.321334$ follows from~\cite{wxxz24}; over every characteristic-zero field, OpenAI proved $\alpha_F>0.465$~\cite{o26a}. Uzna\'nski~\cite{u26_v1} subsequently obtained $\alpha\ge1/2$ and a closed-form bound for general rectangular shapes over characteristic-zero fields.
Rectangular matrix multiplication occurs in all-pairs shortest paths~\cite{z02}, bottleneck paths~\cite{syz11}, clique detection~\cite{eg04}, linear programming~\cite{cls21,v20}, and empirical risk minimization~\cite{lsz19}. The relevant exponent and aspect ratio depend on the application; see~\cite{lu18,l24,cglz25} for further examples.
For all-pairs shortest paths in unweighted directed graphs~\cite{z02}, the running time depends on the parameter $\mu$, defined as the real number satisfying $\omega(1, \mu, 1) = 1 + 2 \mu$. The same parameter appears in algorithms for computing minimum witnesses of Boolean matrix multiplication~\cite{ckl07} and all-pairs bottleneck paths in node-weighted graphs~\cite{syz11}. 
For $k$-clique detection, the exponent $\omega(1, 2, 1)$ arises because 4-cliques in $n$-node graphs can be detected in $O(n^{\omega(1,2,1)+\epsilon})$ time for any $\epsilon > 0$~\cite{eg04}. Rectangular multiplication also enters reductions for larger cliques~\cite{np85,eg04}; see~\cite{wxxz24} for a discussion of how improved rectangular bounds affect these algorithms. The exponent $\omega(1,3,1)$ also governs a Gram-matrix computation in the optimization problem studied in~\cite{lpt+25}. Rectangular multiplication also appears in linear programming~\cite{cls21} and empirical risk minimization~\cite{lsz19}, where it is used to balance update and query costs. The admissible parameter ranges and additional costs depend on the algorithm.

\subsection{Our Results}

We state our first result as follows:
\begin{theorem}[Rectangular polynomial-product bound over every field, informal version of Theorem~\ref{thm:main_formal_1}]
\label{thm:main_informal_1}
Let $F$ be any fixed field and let $a\ge b\ge c\ge0$ be real numbers.
Let $\omega_F(a,b,c)$ be the infimum of the real numbers $p$ such that, for every $\epsilon>0$, the formal product of a $\lceil n^a\rceil\times\lceil n^b\rceil$ matrix and a $\lceil n^b\rceil\times\lceil n^c\rceil$ matrix can be computed by a division-free straight-line program using $O(n^{p+\epsilon})$ additions, subtractions and multiplications over $F$, each with two operands.
Define $c_0:=ab/(a+b)$ if $a+b>0$ and $c_0:=0$ otherwise. Then
\begin{equation}
\label{eq:all_field_rectangular_bound_informal}
 a+b\le\omega_F(a,b,c)\le
 \begin{cases}
 a+b,&c\le c_0,\\[4pt]
 \frac{(ab+bc+ca)^2}{4abc},&c>c_0.
 \end{cases}
\end{equation}
In particular, $\omega_F(a,b,c)=a+b$ whenever $c\le c_0$.
\end{theorem}
The best previous result is due to Uzna\'nski~\cite{u26_v1}, which is
\begin{align}\label{eq:u26_v1_intro}
\omega(a,b,c)\le
\begin{cases}
a+b, & b\ge 2c,\\
a+b+\frac{(2c-b)^2}{4(a+c-b)}, & b<2c.
\end{cases}
\end{align}
 Their bound (Eq.~\eqref{eq:u26_v1_intro}) is weaker than our Theorem~\ref{thm:main_informal_1} (Eq.~\eqref{eq:all_field_rectangular_bound_informal}) and their bound holds only over $\mathbb{C}$. Our bound works for every fixed field.

We state our second result as follows
\begin{theorem}[Table bounds and thresholds, informal version of Theorem~\ref{thm:main_formal_2}]
\label{thm:main_informal_2}
For every fixed field $F$ and every real $a\ge0$, we have
\[
\begin{aligned}
 \omega_F(1,a,1)&\le U_1(a):=\begin{cases}2,&0\le a\le1/2,\\1+a+1/(4a),&a>1/2,\end{cases}\\
 \omega_F(1,a,2)&\le U_2(a):=\begin{cases}3,&0\le a\le2/3,\\3/2+9a/8+1/(2a),&2/3<a<2,\\a+2,&a\ge2.\end{cases}
\end{aligned}
\]
In particular, $\omega_F(1,1/2,1)=2$ and $\omega_F(1,2/3,2)=3$.
Rounding $U_1(a)$ and $U_2(a)$ up to six decimal places gives the two columns of upper bounds in Table~\ref{tab:main}.
\end{theorem}

We state our third result as follows.
\begin{theorem}[Classical balancing parameter, informal version of Theorem~\ref{thm:main_formal_3}]
\label{thm:main_informal_3}
Over every fixed field $F$, the unique nonnegative solution $\mu$ of $\omega_F(1,\mu,1)=1+2\mu$ is $1/2$.
\end{theorem}

Define $\wt\alpha:=\sup\{a\ge0:\omega(1,a,2)=3\}$. The resulting bounds give
\[
 \alpha\ge1/2,\qquad \wt\alpha\ge2/3,\qquad \mu=1/2.
\]
The threshold equalities follow from Theorem~\ref{thm:main_formal_2}; the balancing parameter is determined in Theorem~\ref{thm:main_formal_3}. All three statements hold over every fixed field.

Table~\ref{tab:main} gives upper bounds for 40 values of $a$ up to $11$. Its 80 entries are direct evaluations of the two formulas in Theorem~\ref{thm:main_informal_2}. For example,
\[
 \omega(1,1,1)\le9/4,\qquad \omega(1,1,2)=\omega(1,2,1)\le25/8=3.125,\qquad \omega(1,2,2)=4.
\]

Our fourth result concerns the batch size $\lceil n^a\rceil$ for lazy updates in third- and fourth-order tensor contractions. We balance the amortized update cost against the part of the query cost that is independent of the sparsity $s$.
\begin{theorem}[Optimal batch exponents for lazy updates, informal version of Theorem~\ref{thm:main_formal_4}]
\label{thm:main_informal_4}
Fix a field $F$ and let $I_3:=[0,1]$ and $I_4:=[0,2]$.
Write $\omega(x,y,z):=\omega_F(x,y,z)$ and let $U_1,U_2$ be as in Theorem~\ref{thm:main_informal_2}.
For $a\ge0$ define
\begin{align*}
 f_3(a)&:=\max\{\omega(1,a,2)-a,\omega(1,a,1)\},&
 \wh f_3(a)&:=\max\{U_2(a)-a,U_1(a)\},\\
 f_4(a)&:=\max\{2\omega(1,a/2,1)-a,\omega(1,a,2)\},&
 \wh f_4(a)&:=\max\{2U_1(a/2)-a,U_2(a)\}.
\end{align*}
For $i\in\{3,4\}$, the function $f_i$ has a unique minimizer $a_i^*$ on $I_i$.
These minimizers are the unique solutions in $(0,1]$ of the respective equations
\[
 \omega(1,a_3^*,2)-a_3^*=\omega(1,a_3^*,1),\qquad
 4-a_4^*=\omega(1,a_4^*,2).
\]
The upper bounds $\wh f_i$ have unique minimizers $a_i$ on $I_i$, given by
\begin{align*}
 a_3&:=\frac{2+3\sqrt{2}}{7},&
 f_3(a_3^*)&\le f_3(a_3)\le\wh f_3(a_3)=\frac{58+45\sqrt{2}}{56}<2.172136,\\
 a_4&:=\frac{10+4\sqrt{2}}{17},&
 f_4(a_4^*)&\le f_4(a_4)\le\wh f_4(a_4)=\frac{58-4\sqrt{2}}{17}<3.079009.
\end{align*}
\end{theorem} 

\begin{table}[!ht]
    \centering
    \vspace{2mm}
    \begin{tabular}[t]{|c|c|c|}
        \noalign{\hrule height 1.2pt}
        $a$ & UB $\omega(1,a,1)$ & UB $\omega(1,a,2)$ \\
        \hline
        $\mathbf{1/2}$ & \textbf{2} & 3 \\
        0.55 & 2.004546 & 3 \\
        0.6 & 2.016667 & 3 \\
        0.65 & 2.034616 & 3 \\
        $\mathbf{2/3}$ & 2.041667 & \textbf{3} \\
        0.7 & 2.057143 & 3.001786 \\
        0.75 & 2.083334 & 3.010417 \\
        0.8 & 2.1125 & 3.025 \\
        0.85 & 2.144118 & 3.044486 \\
        0.9 & 2.177778 & 3.068056 \\
        0.95 & 2.213158 & 3.095066 \\
        1 & \textbf{2.25} & 3.125 \\
        1.1 & 2.327273 & 3.192046 \\
        1.2 & 2.408334 & 3.266667 \\
        1.3 & 2.492308 & 3.347116 \\
        1.4 & 2.578572 & 3.432143 \\
        1.5 & 2.666667 & 3.520834 \\
        1.6 & 2.75625 & 3.6125 \\
        1.7 & 2.847059 & 3.706618 \\
        1.8 & 2.938889 & 3.802778 \\
        \noalign{\hrule height 1.2pt}
    \end{tabular}
    \hspace{0.5cm}
    \begin{tabular}[t]{|c|c|c|}
        \noalign{\hrule height 1.2pt}
        $a$ & UB $\omega(1,a,1)$ & UB $\omega(1,a,2)$ \\
        \hline
        1.9 & 3.031579 & 3.900658 \\
        2 & 3.125 & \textbf{4} \\
        2.1 & 3.219048 & 4.1 \\
        2.2 & 3.313637 & 4.2 \\
        2.3 & 3.408696 & 4.3 \\
        2.4 & 3.504167 & 4.4 \\
        2.5 & 3.6 & 4.5 \\
        2.6 & 3.696154 & 4.6 \\
        2.7 & 3.792593 & 4.7 \\
        2.8 & 3.889286 & 4.8 \\
        2.9 & 3.986207 & 4.9 \\
        3 & 4.083334 & 5 \\
        4 & 5.0625 & 6 \\
        5 & 6.05 & 7 \\
        6 & 7.041667 & 8 \\
        7 & 8.035715 & 9 \\
        8 & 9.03125 & 10 \\
        9 & 10.027778 & 11 \\
        10 & 11.025 & 12 \\
        11 & 12.022728 & 13 \\
        \noalign{\hrule height 1.2pt}
    \end{tabular}
    \caption{ Every entry is obtained by substituting its row parameter into Theorem~\ref{thm:main_informal_2}. The rows $a=1/2$ and $a=2/3$ give $\alpha\ge1/2$ and $\wt\alpha\ge2/3$. Theorem~\ref{thm:main_informal_3} gives $\mu=1/2$. For $a\ge2$, the asymmetric bound equals the flattening lower bound $a+2$.}
    \label{tab:main}
\end{table}
\subsection{Applications of Asymmetric Matrix Multiplication}
We describe four applications of the bounds on $\omega(1,a,2)$: dynamic third- and fourth-order tensor contractions, projection-matrix maintenance in linear programming, and batched matrix products in semidefinite programming.
\subsubsection{Dynamic Third-Order Tensor Contractions}
Consider a dynamic tensor contraction problem in which each iteration consists of a rank-$1$ update followed by a contraction query. Given a third-order tensor $A \in \R^{n \times n \times n}$ and a vector $h \in \R^{n}$, we use $A[I,I,h]$ to denote the $n \times n$ matrix with
$(A[I,I,h])_{i,j} := \sum_{\ell=1}^n A_{i,j,\ell} h_{\ell}$
for all $i \in [n]$ and $j \in [n]$. Given three matrices $U, V, W \in \R^{n \times k}$, we use $U \otimes V \otimes W$ to denote the $n \times n \times n$ tensor whose $(i,j,\ell)$-entry is $\sum_{p=1}^k U_{i,p} V_{j,p} W_{\ell,p}$. Note that $U\otimes V \otimes W[I,I,h] = U \otimes V \otimes (h^\top W)$.
\begin{definition}
Consider the sequences of update vectors $\{ u_1, \cdots, u_T \} \subset \R^n$, $\{ v_1, \cdots, v_T \} \subset \R^n$, $\{ w_1, \cdots, w_T \} \subset \R^n$, and the sequence of $s$-sparse query vectors $\{h_1, h_2 , \cdots, h_T\} \subset \R^n$. At iteration $t$, we receive $(u_t,v_t,w_t,h_t) \in \R^n \times \R^n \times \R^n \times \R^n$. The goal is to return
$(\sum_{i=1}^t u_i \otimes v_i \otimes w_i ) [I, I, h_t]$
for each iteration $t\in[T]$.
\end{definition}
Throughout these applications, a cost written as $n^{\omega(\cdot)}$ allows an arbitrarily small fixed positive slack in the exponent, since $\omega$ is an infimum. We use $U_1,U_2$ from Theorem~\ref{thm:main_informal_2} and the dimension lower bound, permutation symmetry and homogeneity from Lemma~\ref{lem:arithmetic_rank}. For tensor queries we may take $s\le n$ since the support has size at most $n$. The following theorem gives a data structure based on lazy updates and shows how its complexity depends on $\omega(1,a,2)$. 
\begin{theorem}\label{thm:lazy_3rd_tensor}
For every $a>0$, there is a data structure with $O(n^3)$ initialization time, $n^{\omega(1,a,2)-a}$ amortized update time and $n^{\omega(1,a,1)}+n^2 s$ worst-case query time. It supports any $s$-sparse query $h_t$ and returns $\sum_{i=1}^{t} (u_i \otimes v_i \otimes w_i )[I,I,h_t]$ exactly.   
\end{theorem}
\begin{proof}
Set $K:=\lceil n^a\rceil$ and initialize $A\in\R^{n\times n\times n}$ to zero. Append $u_t,v_t,w_t$ to the pending matrices $U,V,W$, respectively, in $O(n)$ time. When the batch reaches $K$ columns, add $U\otimes V\otimes W$ to $A$ and clear the batch before the query. Thus $A$ and the pending columns together represent exactly the first $t$ updates. For the query, pad the pending matrices to $K$ columns with zeros.

To answer a query, we contract the stored tensor and the pending low-rank update separately. For the stored tensor, we compute $A[I,I,h_t]$, which takes $O(n^2s)$ time. For the pending update, we compute $ (U \otimes V \otimes W)[I,I,h_t] =  U \otimes V \otimes (h_t^\top W)$. Direct evaluation requires $O(n^2K)$ time to form an $n \times n$ matrix, with $O(K)$ operations per entry. 

We instead express the contraction as a matrix product. Computing $h_t^\top W$ takes $O(Ks)$ operations. Forming $Y \in \R^{n \times K}$, where the $i$-th row of $Y$ is the Hadamard product of the $i$-th row of $V$ and the vector $h_t^\top W$, requires $nK$ operations. Finally, computing $U Y^\top$ takes $\Tmat(n,K,n)$ time. 
The matrix $UY^\top$ represents the contracted tensor $U\otimes V\otimes(h_t^\top W)$. Indeed, writing $z:=h_t^\top W$, its $(i,j)$-entry is $\langle U_{i,*},z\circ V_{j,*}\rangle=\sum_{p=1}^K U_{i,p}V_{j,p}z_p$, which is the corresponding entry of the contraction.
Padding, forming the factors and adding the two answers cost $O(nK+Ks+n^2)$ in total. Since $s\le n$ and $\omega(1,a,1)\ge\max\{2,1+a\}$, these costs are covered by the product exponent. The query therefore costs $n^{\omega(1,a,1)}+n^2s$, with $\omega(1,a,1)\le U_1(a)$. 

For a full batch, we compute $U\otimes V\otimes W$ in two steps. First, we construct an intermediate $n^2 \times K$ matrix $V' := V \oslash W$ whose $j + (\ell-1)n$-th row is the Hadamard product\footnote{For vectors $a,b$ of the same length, we use $a\circ b$ to denote their Hadamard product, defined by $(a\circ b)_i := a_i b_i$.} of the $j$-th row of $V$ and the $\ell$-th row of $W$, which takes $O(n^2K)$ time. Next, we compute $U \cdot (V')^\top \in \R^{n \times n^2}$, which takes $\Tmat(n,K,n^2)$ time (the $n \times n^2$ matrix is a reshaping of the $n \times n \times n$ tensor\footnote{The $(i,j+(\ell-1)n)$-th entry of $U \cdot (V')^\top$ is $\langle U_{i,*}, V_{j,*} \circ W_{\ell,*} \rangle = \sum_{p=1}^K U_{i,p} V_{j,p} W_{\ell,p}$. Here $\circ$ denotes the Hadamard product.}). Forming $V'$ and adding the product to $A$ cost $O(n^2K+n^3)$. Since $\omega(1,a,2)\ge\max\{3,2+a\}$, the entire batch costs $n^{\omega(1,a,2)}$. Dividing by $K$ gives the amortized update exponent $\omega(1,a,2)-a\le U_2(a)-a$. 
\end{proof}
\begin{remark}
The same running times hold for each of the query forms $[I,I,h_t]$, $[I,h_t,I]$, and $[h_t,I,I]$.
\end{remark}
To balance the update time and query time in Theorem~\ref{thm:lazy_3rd_tensor}, we first consider the part of the cost that is independent of query sparsity:
\[n^{\max\{\omega(1,a,2)-a,\omega(1,a,1)\}}.\] 
\begin{problem} \label{pro:3rd_tensor}
Determine the minimum over $a \in [0,1]$:  
\begin{align*}
\min_{a \in [0,1] }\max\{ \omega(1,a,2)-a , \omega(1,a,1) \}. 
\end{align*}
\end{problem}
By Theorem~\ref{thm:main_informal_4}, $a_3^*$ uniquely minimizes $f_3$, and the explicit upper bound $\wh f_3$ is minimized at
\[
 a_3:=\frac{2+3\sqrt2}{7},\qquad U_2(a_3)-a_3=U_1(a_3)=\frac{58+45\sqrt2}{56}<2.172136.
\]
Indeed, $2/3<a_3<1$ and the balancing equation on this interval is $7a^2-4a-2=0$. Choose $0<\epsilon<2.172136-\wh f_3(a_3)$ in the multiplication bounds. After initialization, the amortized time per iteration is $O(n^{2.172136}+n^2s)$, which is $O(n^{2.172136})$ when $s\le n^{0.172136}$.
\definecolor{tensorBlue}{HTML}{1E90FF}
\definecolor{tensorGreen}{HTML}{008000}
\pgfplotsset{
  tensor axis/.style={
    scale only axis,width=.50\linewidth,height=.37\linewidth,
    axis lines=box,axis line style={black,line width=.5pt},
    tick align=outside,xtick pos=bottom,ytick pos=left,
    tick style={black,line width=.5pt},major tick length=2.2pt,
    tick label style={font=\footnotesize,inner sep=1.8pt,
      /pgf/number format/fixed,/pgf/number format/fixed zerofill,/pgf/number format/precision=2},
    xlabel style={font=\small},ylabel style={font=\small},
    ylabel={Exponent upper bound},
    grid=major,major grid style={draw=black!31,draw opacity=.5,
      line width=.48pt,dash pattern=on 1.8pt off .8pt},
    xmin=.8,xmax=1,xtick={.8,.85,.9,.95,1},scaled ticks=false,
    legend pos=south west,legend cell align=left,
    legend style={draw=black!18,fill=white,rounded corners=1.2pt,
      font=\footnotesize,inner sep=2.8pt,row sep=1pt,cells={anchor=west},column sep=2pt},
    legend image post style={mark=none},
    domain=.8:1,samples=101,clip mode=individual,clip marker paths=false
  },
  tensor line/.style={line width=1.45pt,line join=round,line cap=round,
    draw opacity=.9,mark=*,mark size=1.85pt,mark repeat=5,
    mark options={solid,draw opacity=1,fill opacity=1,line width=.45pt}}
}
\newcommand{\tensorStar}[3]{\draw[red,line width=.86pt,dash pattern=on 3.2pt off 1.4pt]
    (axis cs:.8,#2) -- (axis cs:#1,#2) -- (axis cs:#1,#3);
  \node[star,star points=5,star point ratio=2.618034,minimum size=8.6pt,
        inner sep=0pt,outer sep=0pt,fill=red,draw=red,line join=round,line width=.6pt]
        at (axis cs:#1,#2) {};
}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}
  \begin{axis}[tensor axis,ymin=2.06,ymax=2.26,ytick={2.06,2.10,2.14,2.18,2.22,2.26},
               xlabel={Parameter $a$ near $a_3$}]
    \addplot[tensor line,tensorBlue] {1.5+x/8+1/(2*x)};
    \addlegendentry{$U_2(a)-a$}
    \addplot[tensor line,tensorGreen] {1+x+1/(4*x)};
    \addlegendentry{$U_1(a)$}
    \tensorStar{0.8918058124456122}{2.172135898335523}{2.06}
  \end{axis}
\end{tikzpicture}
\caption{Running-time bound for third-order tensor contractions from Theorem~\ref{thm:main_informal_2} (see Problem~\ref{pro:3rd_tensor}).
  By Theorem~\ref{thm:main_informal_4}, the larger exponent attains its minimum at $a_3\approx 0.891806$ (red star), where \mbox{$U_2(a_3)-a_3=U_1(a_3)<2.172136$}.
  The additional query cost is $O(n^2s)$.}
\label{fig:3rd_tensor}
\end{figure}
\subsubsection{Dynamic Fourth-Order Tensor Contractions}
For the fourth-order problem, we use analogous notation. Given a fourth-order tensor $A \in \R^{n \times n \times n \times n}$ and a vector $h \in \R^{n}$, we use $A[I,I,I,h]$ to denote the $n \times n \times n$ tensor with
\[(A[I,I,I,h])_{i_1,i_2,i_3} := \sum_{\ell=1}^n A_{i_1,i_2,i_3,\ell} h_{\ell}\]
for all $i_1, i_2, i_3 \in [n]$. Given four matrices $U, V, W, X \in \R^{n \times k}$, we use $U \otimes V \otimes W \otimes X$ to denote the $n \times n \times n \times n$ tensor whose $(i_1,i_2,i_3,i_4)$-entry is $\sum_{p=1}^k U_{i_1,p} V_{i_2,p} W_{i_3,p} X_{i_4,p}$. Note that $( U\otimes V \otimes W \otimes X) [I,I,I,h] = U \otimes V \otimes W \otimes (h^\top X)$.
\begin{definition}
Consider four sequences of update vectors $\{ u_{i,1}, \cdots, u_{i,T} \} \subset \R^n$ for $i \in [4]$, and a sequence of $s$-sparse query vectors $\{h_1, h_2 , \cdots h_T\}$.

At iteration $t$, we receive $\{ u_{1,t}, u_{2,t}, u_{3,t}, u_{4,t}, h_t \} \in \R^n \times \R^n \times \R^n \times \R^n \times \R^n$. The goal is to return $(\sum_{i=1}^t u_{1,i} \otimes u_{2,i} \otimes u_{3,i} \otimes u_{4,i} ) [I, I, I, h_t]$ for each iteration $t\in[T]$.
\end{definition}
These third- and fourth-order formulations illustrate the role of $\omega(1,a,2)$. Higher-order formulations are discussed in~\cite{s26}.
The following theorem gives the corresponding data structure and its dependence on $\omega(1,a,2)$. 
\begin{theorem}\label{thm:lazy_4th_tensor}
Let $a>0$. There is a data structure with $O(n^4)$ initialization time, $n^{\omega(2,a,2)-a}$ amortized update time and $n^{\omega(1,a,2)} + n^3 s$ worst-case query time. In each iteration $t$, it supports any $s$-sparse query $h_t$ and returns $(\sum_{i=1}^t u_{1,i} \otimes u_{2,i} \otimes u_{3,i} \otimes u_{4,i} ) [I, I, I, h_t]$ exactly. 
\end{theorem}
\begin{proof}
Set $K:=\lceil n^a\rceil$ and initialize $A\in\R^{n\times n\times n\times n}$ to zero. Append $u_{i,t}$ to the pending matrix $U_i$ for each $i\in[4]$ in $O(n)$ total time. When the batch reaches $K$ columns, add $U_1\otimes U_2\otimes U_3\otimes U_4$ to $A$ and clear the batch before the query. For the query, pad the pending matrices to $K$ columns with zeros.

To answer a query, we contract the stored tensor and the pending low-rank update separately. The stored-tensor contraction is $A[I,I,I,h_t] \in \R^{n \times n \times n}$. This takes $O(n^3 s)$ time, since there are $n^3$ entries and each entry requires $O(s)$ operations. The pending-update contraction is $ U_1 \otimes U_2 \otimes U_3 \otimes (h_t^\top U_4)$. Direct evaluation of the low-rank part takes $O(n^3K)$ time, because the output has $n^3$ entries, each requiring $O(K)$ time. 

We instead evaluate the contraction through matrix products. First, computing $h_t^\top U_4$ takes $O(Ks)$ time. Form $V_2 \in \R^{n\times K}$ whose $i$-th row is the Hadamard product of the $i$-th row of $U_3$ and $h_t^\top U_4$. This takes $O(nK)$ time. We then form $V_1 := U_1 \oslash U_2$, where $V_1$ has dimensions $n^2 \times K$, with each row of $V_1$ given by the Hadamard product of one row from $U_1$ and one row from $U_2$. This takes $O(n^2 K)$ time. Finally, we compute $V_1 V_2^\top$, which takes $\Tmat(n^2,K,n)$ time. The matrix $V_1V_2^\top$ is the $n^2\times n$ matricization of the requested contraction, since the $(i_1 + (i_2-1)n, i_3)$-th entry of $V_1V_2^\top$ is $\langle U_{1, i_1, *} \circ U_{2, i_2, *}, z \circ U_{3, i_3, *}\rangle = \sum_{p=1}^K U_{1, i_1, p} U_{2, i_2, p}U_{3,i_3,p}z_p$, where $z:=h_t^\top U_4$. The other operations on the pending updates and the addition of the two answers cost $O(Ks+n^2K+n^3)$. Since $s\le n$ and
\[
 \max\{3,2+a\}\le\omega(2,a,1)=\omega(1,a,2),
\]
the total query time is $n^{\omega(1,a,2)}+n^3s$. 

To incorporate the pending updates into $A$ every $K$ iterations, we compute $U_1 \otimes U_2 \otimes U_3 \otimes U_4$. 
Direct evaluation of this tensor takes $O(n^4K)$ time, since it has $n^4$ entries and each entry requires $O(K)$ operations. An equivalent matrix formulation computes the $n^2 \times n^2$ matrix $W_1 W_2^\top$. Specifically, let $W_1 := U_1 \oslash U_2$ and $W_2 := U_3 \oslash U_4$. There is a natural correspondence between $W_1W_2^\top$ and $U_1 \otimes U_2 \otimes U_3 \otimes U_4$, since the $(i_1 + (i_2-1)n, i_3 + (i_4-1)n)$-th entry of $W_1W_2^\top$ is $\langle U_{1, i_1, *} \circ U_{2, i_2, *}, U_{3, i_3, *} \circ U_{4, i_4, *}\rangle = \sum_{p=1}^K U_{1, i_1, p} U_{2, i_2, p} U_{3, i_3, p} U_{4, i_4, p}$. 
Computing $W_1W_2^\top$ takes $\Tmat(n^2,K,n^2)$ time. Forming the two factors and adding the product to $A$ cost $O(n^2K+n^4)$. Since
\[
 \max\{4,2+a\}\le\omega(2,a,2)=2\omega(1,a/2,1),
\]
the entire batch costs $n^{\omega(2,a,2)}$. Dividing by $K$ gives the amortized update time $n^{\omega(2,a,2)-a}$.
\end{proof}
By Theorem~\ref{thm:main_informal_2}, the amortized update exponent is at most $2U_1(a/2)-a$ and the query exponent independent of $s$ is at most $U_2(a)$. To balance the update time and query time in Theorem~\ref{thm:lazy_4th_tensor}, we consider the following problem. 
\begin{problem} \label{pro:4th_tensor}
Determine the minimum over $a\in [0,2]$:
\begin{align*}
    \min_{a \in [0,2]} \max\{ 2 \omega(1,a/2,1) - a, \omega(1,a,2) \}.
\end{align*}
\end{problem}
By Theorem~\ref{thm:main_informal_4}, $a_4^*$ uniquely minimizes $f_4$. For $0\le a\le1$, we have $\omega(2,a,2)=4$ since $U_1(a/2)=2$. The explicit upper bound $\wh f_4$ is minimized at
\[
 a_4:=\frac{10+4\sqrt2}{17},\qquad 4-a_4=U_2(a_4)=\frac{58-4\sqrt2}{17}<3.079009.
\]
Here $2/3<a_4<1$ and the balancing equation on this interval is $17a^2-20a+4=0$. Choose $0<\epsilon<3.079009-\wh f_4(a_4)$ in the multiplication bounds. After initialization, the amortized time per iteration is $O(n^{3.079009}+n^3s)$, which is $O(n^{3.079009})$ when $s\le n^{0.079009}$.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}
  \begin{axis}[tensor axis,ymin=2.97,ymax=3.21,ytick={3,3.05,3.10,3.15,3.20},
               xlabel={Parameter $a$ near $a_4$}]
    \addplot[tensor line,tensorBlue] {4-x};
    \addlegendentry{$2U_1(a/2)-a$}
    \addplot[tensor line,tensorGreen] {1.5+9*x/8+1/(2*x)};
    \addlegendentry{$U_2(a)$}
    \tensorStar{0.9209914264407282}{3.079008573559272}{2.97}
  \end{axis}
\end{tikzpicture}
\caption{Running-time bound for fourth-order tensor contractions from Theorem~\ref{thm:main_informal_2} (see Problem~\ref{pro:4th_tensor}).
  By Theorem~\ref{thm:main_informal_4}, the larger exponent attains its minimum at $a_4\approx 0.920991$ (red star), where \mbox{$4-a_4=U_2(a_4)<3.079009$}.
  The additional query cost is $O(n^3s)$.}
\label{fig:4th_tensor}
\end{figure}
\subsubsection{Linear Programming}
Projection maintenance is a matrix-product subroutine in interior-point methods~\cite{cls21,lsz19}. Let $A\in\R^{m\times n}$ have full row rank, and let $W$ be a positive diagonal matrix. Write
\[
 D:=\sqrt W,\qquad B:=A^\top(AWA^\top)^{-1}A,\qquad P:=DBD.
\]
For example, one may take $W:=\diag(x/s)$ when the primal and slack vectors $x,s$ are positive, with division taken componentwise.

Suppose that $W'$ is positive diagonal and differs from $W$ in at most $K$ entries, and define $D',B',P'$ analogously. Then $\operatorname{rank}(D'-D)\le K$. Also, $AWA^\top-AW'A^\top$ has rank at most $K$, so the inverse identity
\[
 (AW'A^\top)^{-1}-(AWA^\top)^{-1}
 =(AW'A^\top)^{-1}A(W-W')A^\top(AWA^\top)^{-1}
\]
implies $\operatorname{rank}(B'-B)\le K$. Decomposing the projector update as
\[
 P'-P=(D'-D)B'D'+D(B'-B)D'+DB(D'-D)
\]
gives $\operatorname{rank}(P'-P)\le3K$. Thus the update has rank $O(K)$, although it need not have rank at most $K$.

Given factors $P'-P=UV^\top$ with $U,V\in\R^{n\times r}$ and $r\le3K$, forming the full update costs $O(\Tmat(n,r,n))$. For a specified sketch or collection of selected columns represented by $S\in\R^{n\times q}$, we can instead compute
\[
 (P'-P)S=U(V^\top S)
\]
using $O(\Tmat(r,n,q)+\Tmat(n,r,q))$ arithmetic operations.

Fix $a\ge0$ and take $K:=\lceil n^{a/2}\rceil$ and $q:=\lceil\sqrt n\rceil$. Splitting the columns of $U,V$ into at most three groups of size at most $K$ and adding the results changes the cost by at most a constant factor relative to width $K$. By permutation symmetry, homogeneity and Theorem~\ref{thm:main_informal_2}, we have
\[
 \omega(1,a/2,1)\le U_1(a/2),\qquad
 \omega(a/2,1,1/2)=\omega(1,a/2,1/2)=\frac{\omega(1,a,2)}{2}\le\frac{U_2(a)}{2}.
\]
Thus, for every fixed $\epsilon>0$, the full update takes $O(n^{U_1(a/2)+\epsilon})$ operations and the sketched update takes $O(n^{U_2(a)/2+\epsilon})$. For $a\le1$ the full update has exponent at most $2$. For $a\le2/3$ the sketched update has exponent at most $3/2$. At $a=1$ the respective bounds are $2$ and $25/16$.
These bounds assume that the factors and $S$ are already available. Constructing the factors, choosing a suitable sketch and maintaining other solver quantities require separate analyses.

\subsubsection{Semidefinite Programming}
In semidefinite programming~\cite{jklps20}, the input includes $m$ matrices $A_1, \cdots, A_m$, each of size $n \times n$. In each iteration, we need to compute $XA_i Y$ for all $i \in [m]$. Let $X$ and $Y^\top$ be matrices of dimensions $s \times n$ (these matrices can be either slack or sketching matrices, depending on the specific algorithm). Computing the products separately takes $O(m(\Tmat(s,n,n)+\Tmat(s,n,s)))$ time. We can batch them into two products.

First, multiply the $s\times n$ matrix $X$ by the $n\times mn$ matrix formed by concatenating the $A_i$. We obtain
\[
 X[A_1~\cdots~A_m]=[XA_1~\cdots~XA_m].
\]
Stack the $s\times n$ output blocks vertically to form an $sm\times n$ matrix. Multiplying it by $Y$ gives
\[
 [(XA_1)^\top~\cdots~(XA_m)^\top]^\top Y
 =[(XA_1Y)^\top~\cdots~(XA_mY)^\top]^\top.
\]
The products cost $O(\Tmat(s,n,mn)+\Tmat(sm,n,s))$ in total. Each can also be computed in $m$ blocks at the cost of the separate products.

Take $s=m:=\lceil n^b\rceil$ for fixed $b\ge0$. The first product has dimensions $m\times n$ by $n\times mn$, and the second has dimensions $m^2\times n$ by $n\times m$. By permutation symmetry and monotonicity, the larger exponent is
\[
 \max\{\omega(b,1,1+b),\omega(2b,1,b)\}=\omega(1,b,\max\{1+b,2b\}).
\]
The lower bound $\omega(b,1,1+b)\ge\max\{2+b,1+2b\}$ covers the $O(mn^2)$ cost of concatenating the inputs and the $O(m^2n)$ cost of reshaping the intermediate matrix.
By Theorem~\ref{thm:main_informal_2} and homogeneity, the three choices of $m$ give the following bounds for every fixed $\epsilon>0$.
\[
\begin{array}{c|cc|c}
 m & \omega(b,1,1+b) & \omega(2b,1,b) & \text{Total time}\\ \hline
 \lceil\sqrt n\rceil & U_2(3)/2=5/2 & U_1(1/2)=2 & O(n^{5/2+\epsilon})\\
 n & \le U_2(1)=25/8 & \le U_2(1)=25/8 & O(n^{25/8+\epsilon})\\
 n^2 & U_2(3)=5 & U_2(4)=6 & O(n^{6+\epsilon})
\end{array}
\]
In the first and last rows, both exponents meet the dimension lower bound in Theorem~\ref{thm:main_informal_1} for general matrix products of the indicated sizes.

These bounds apply to matrix-product subroutines in LP and SDP algorithms. An improved running time for a complete solver also requires analyzing its update schedule, sampling guarantees, and numerical precision.

%% file: 03_preli.tex
\section{Preliminaries}\label{sec:prelim}
For a positive integer $n$, write $[n]:=\{1,2,\ldots,n\}$. We use $\widetilde O(f)$ to suppress factors polynomial in $\log f$. All matrix multiplication costs are measured in arithmetic operations over a fixed field. We use division-free straight-line programs that compute the formal matrix-product polynomials; field constants may depend on the dimensions. These are algebraic operation counts, not bit-complexity bounds.
\begin{definition}\label{def:omega}
For positive integers $n,d,m$, let $\Tmat(n,d,m)$ denote the cost of an algorithm that multiplies an $n\times d$ matrix by a $d\times m$ matrix. The exponent $\omega$ is the infimum of $c$ for which square multiplication costs $O(n^{c+\epsilon})$ for every fixed $\epsilon>0$. Throughout the paper, the notation $n^\omega$ in exponent comparisons allows this arbitrarily small slack; an algorithm with cost $O(n^\omega)$ need not exist.
\end{definition}
\begin{fact}[Permutation symmetry; see~\cite{bcs97,b13,jklps20}]\label{fac:Tmat}
The matrix-multiplication exponent is invariant under all permutations of the three matrix dimensions. Transposition and the bilinear transposition principle transfer algorithms between these permutations with constant-factor arithmetic overhead.
\end{fact}
\begin{definition}\label{def:omega_function}
For nonnegative real numbers $b,a,c$, the exponent $\omega(b,a,c)$ is the infimum of the exponents governing the cost of multiplying matrices of dimensions $\lceil n^b\rceil\times\lceil n^a\rceil$ and $\lceil n^a\rceil\times\lceil n^c\rceil$, with arbitrarily small positive exponent slack. We write $\omega:=\omega(1,1,1)$. The exponent is homogeneous, convex, and nondecreasing in each argument, and satisfies $\omega(b,a,c)\ge\max\{a+b,a+c,b+c\}$ by flattening rank. Convex interpolation and blocking therefore preserve valid upper bounds.
\end{definition}

%% file: 30_proof.tex
\section{Rectangular bounds over every field}
\label{sec:rectangular_bounds}

\subsection{Main results}
\label{sec:main_results}

\begin{theorem}[Rectangular polynomial-product bound over every field, formal version of Theorem~\ref{thm:main_informal_1}]
\label{thm:main_formal_1}
Let $F$ be any fixed field and let $a_1,a_2,a_3$ be nonnegative reals.
Write $A\ge B\ge C$ for these three numbers in decreasing order.
Let $\omega_F(a_1,a_2,a_3)$ be the infimum of the real numbers $p$ such that, for every $\epsilon>0$, the formal product of a $\lceil n^{a_1}\rceil\times\lceil n^{a_2}\rceil$ matrix and a $\lceil n^{a_2}\rceil\times\lceil n^{a_3}\rceil$ matrix can be computed by a division-free straight-line program using $O(n^{p+\epsilon})$ additions, subtractions and multiplications over $F$, each with two operands.
Define $C_0:=AB/(A+B)$ if $A+B>0$ and $C_0:=0$ otherwise. Then
\begin{equation}
\label{eq:all_field_rectangular_bound}
 A+B\le\omega_F(a_1,a_2,a_3)\le
 \begin{cases}
 A+B,&C\le C_0,\\[4pt]
 \dfrac{A+B+C}{2}+\dfrac{AB/C+AC/B+BC/A}{4},&C>C_0.
 \end{cases}
\end{equation}
In particular, $\omega_F(a_1,a_2,a_3)=A+B$ whenever $C\le C_0$.
\end{theorem}
\begin{proof}
Let $P$ be the prime subfield of $F$ and let $K$ be an algebraic closure of $P$ in Lemma~\ref{lem:coefficient_field}.
Denote the upper bound in Eq.~\eqref{eq:all_field_rectangular_bound} by $E$.
For an integer $N\ge2$, define $l_i:=\lceil N^{a_i}\rceil$ and $\mathsf{MM}(N):=\langle l_1,l_2,l_3\rangle$ as in Definition~\ref{def:matrix_tensor}.
By Lemma~\ref{lem:rank_attainment}, choose a multiplicative function $\lambda$ attaining $\widetilde R_K(\mathsf{MM}(N))$.
For the dot tensors of Definition~\ref{def:dot_sectors} we have
\[
 \widetilde R_K(\mathsf{MM}(N))=\lambda(\mathsf{MM}(N))
 =l_1^{\rho_Y}l_2^{\rho_Z}l_3^{\rho_X}
 \le 8N^{a_1\rho_Y+a_2\rho_Z+a_3\rho_X},
\]
where the first step is the choice of $\lambda$, the second step follows from Lemma~\ref{lem:dot_exponents}, and the last step uses $l_i\le2N^{a_i}$ and $0\le \rho_X,\rho_Y,\rho_Z\le1$.

By Lemma~\ref{lem:convolution_angular}, the three angles $\arccos\sqrt{\rho_i}$ sum to at least $\pi/2$.
Order the pairs $(a_1,\rho_Y)$, $(a_2,\rho_Z)$ and $(a_3,\rho_X)$ by decreasing first coordinate.
Lemma~\ref{lem:angular_optimization} gives $a_1\rho_Y+a_2\rho_Z+a_3\rho_X\le E$.
We have
\[
 A+B\le\omega_F(a_1,a_2,a_3)\le\omega_K(a_1,a_2,a_3)
 \le\log_N\widetilde R_K(\mathsf{MM}(N))\le E+\log_N8,
\]
where the first and third steps follow from Lemma~\ref{lem:arithmetic_rank}, the second step follows from Lemma~\ref{lem:rectangular_descent}, and the last step uses the bound on $\widetilde R_K(\mathsf{MM}(N))$.
Letting $N$ tend to infinity proves both bounds.
\end{proof}

\begin{theorem}[Table bounds and thresholds, formal version of Theorem~\ref{thm:main_informal_2}]
\label{thm:main_formal_2}
For a fixed field $F$, write $\omega(x,y,z):=\omega_F(x,y,z)$.
Both columns of bounds in Table~\ref{tab:main} are valid. More generally, for $a\ge0$,
\begin{equation}
\label{eq:table_closed_forms}
\begin{aligned}
 \omega(1,a,1)&\le U_1(a):=\begin{cases}2,&0\le a\le1/2,\\1+a+1/(4a),&a>1/2,\end{cases}\\
 \omega(1,a,2)&\le U_2(a):=\begin{cases}3,&0\le a\le2/3,\\3/2+9a/8+1/(2a),&2/3<a<2,\\a+2,&a\ge2.\end{cases}
\end{aligned}
\end{equation}
In particular, $\omega(1,1/2,1)=2$ and $\omega(1,2/3,2)=3$.
Thus $\alpha:=\sup\{a\ge0:\omega(1,a,1)=2\}\ge1/2$ and $\wt\alpha:=\sup\{a\ge0:\omega(1,a,2)=3\}\ge2/3$.
\end{theorem}
\begin{proof}
For $(1,a,1)$ with $a\le1$, the sorted shape is $(1,1,a)$, so the first branch of Theorem~\ref{thm:main_formal_1} applies exactly when $a\le1/2$.
For $a>1$ the sorted shape is $(a,1,1)$ and $1>a/(a+1)$.
The second branch is symmetric in the three positive arguments and gives
\[
 \frac{2+a}{2}+\frac{1/a+2a}{4}=1+a+\frac{1}{4a}.
\]

For $(1,a,2)$ with $a\le1$ the sorted shape is $(2,1,a)$ and the first branch applies exactly when $a\le2/3$.
For $1\le a\le2$ the shape is $(2,a,1)$ and $1\le2a/(2+a)$ holds only at $a=2$.
For $a\ge2$ the shape is $(a,2,1)$ and $1\le2a/(a+2)$ always holds.
For $2/3<a<2$ the second branch gives
\[
 \frac{3+a}{2}+\frac{2/a+2a+a/2}{4}=\frac32+\frac{9a}{8}+\frac{1}{2a}.
\]
The lower bound in Eq.~\eqref{eq:all_field_rectangular_bound} gives equality on every first branch, including both stated thresholds.

Number the rows of Table~\ref{tab:main} from top to bottom in the left half and then in the right half.
For row $j$ with parameter $a=m/n$ and displayed bounds $q_1,q_2$, define $d_{i,j}:=10^6(q_i-U_i(a))$.
For $a>1/2$ we have $U_1(a)=(2m+n)^2/(4mn)$, and for $2/3<a<2$ we have $U_2(a)=(3m+2n)^2/(8mn)$.
For example, at $a=11/20$ we get $U_1(a)=441/220$ and $d_{1,2}=2004546-10^6(441/220)=6/11$.
Substituting the row fractions into Eq.~\eqref{eq:table_closed_forms} gives
\[
\begin{array}{c|c|cccccccccc}
 i&j&\multicolumn{10}{c}{d_{i,j}\text{ in increasing order of }j}\\
 \hline
 1&1\text{--}10&0&6/11&1/3&8/13&1/3&1/7&2/3&0&6/17&2/9\\
 2&1\text{--}10&0&0&0&0&0&2/7&1/3&0&12/17&4/9\\
 1&11\text{--}20&2/19&0&3/11&2/3&4/13&4/7&1/3&0&3/17&1/9\\
 2&11\text{--}20&4/19&0&6/11&1/3&8/13&1/7&2/3&0&6/17&2/9\\
 1&21\text{--}30&1/19&0&8/21&7/11&8/23&1/3&0&2/13&11/27&2/7\\
 2&21\text{--}30&2/19&0&0&0&0&0&0&0&0&0\\
 1&31\text{--}40&3/29&2/3&0&0&1/3&5/7&0&2/9&0&8/11\\
 2&31\text{--}40&0&0&0&0&0&0&0&0&0&0
\end{array}
\]
Every difference lies in $[0,1)$, so each $q_i$ equals $10^{-6}\lceil10^6 U_i(a)\rceil$.
\end{proof}

\begin{theorem}[Classical balancing parameter, formal version of Theorem~\ref{thm:main_informal_3}]
\label{thm:main_formal_3}
Over every fixed field $F$, the unique nonnegative solution $\mu$ of $\omega_F(1,\mu,1)=1+2\mu$ is $1/2$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:main_formal_2} gives $\omega_F(1,1/2,1)=2=1+2(1/2)$.
For $0\le a<1/2$, Theorem~\ref{thm:main_formal_1} gives $\omega_F(1,a,1)\ge2>1+2a$.
For $a>1/2$ we have
\[
 1+2a-\omega_F(1,a,1)\ge 1+2a-U_1(a)=\frac{(2a-1)(2a+1)}{4a}>0,
\]
where the first step follows from Theorem~\ref{thm:main_formal_2}, the second step substitutes Eq.~\eqref{eq:table_closed_forms}, and the last step uses $2a>1$.
\end{proof}

\begin{theorem}[Optimal batch exponents for lazy updates, formal version of Theorem~\ref{thm:main_informal_4}]
\label{thm:main_formal_4}
Fix a field $F$ and let $I_3:=[0,1]$ and $I_4:=[0,2]$.
Write $\omega(x,y,z):=\omega_F(x,y,z)$ and let $U_1,U_2$ be as in Theorem~\ref{thm:main_formal_2}.
For $a\ge0$ define
\begin{align*}
 f_3(a)&:=\max\{\omega(1,a,2)-a,\omega(1,a,1)\},&
 \wh f_3(a)&:=\max\{U_2(a)-a,U_1(a)\},\\
 f_4(a)&:=\max\{2\omega(1,a/2,1)-a,\omega(1,a,2)\},&
 \wh f_4(a)&:=\max\{2U_1(a/2)-a,U_2(a)\}.
\end{align*}
For $i\in\{3,4\}$, the function $f_i$ has a unique minimizer $a_i^*$ on $I_i$.
These minimizers are the unique solutions in $(0,1]$ of the respective equations
\[
 \omega(1,a_3^*,2)-a_3^*=\omega(1,a_3^*,1),\qquad
 4-a_4^*=\omega(1,a_4^*,2).
\]
The upper bounds $\wh f_i$ have unique minimizers $a_i$ on $I_i$, given by
\begin{align*}
 a_3&:=\frac{2+3\sqrt{2}}{7},&
 f_3(a_3^*)&\le f_3(a_3)\le\wh f_3(a_3)=\frac{58+45\sqrt{2}}{56}<2.172136,\\
 a_4&:=\frac{10+4\sqrt{2}}{17},&
 f_4(a_4^*)&\le f_4(a_4)\le\wh f_4(a_4)=\frac{58-4\sqrt{2}}{17}<3.079009.
\end{align*}
\end{theorem}
\begin{proof}
Let $(G(a),H(a))$ denote either $(\omega(1,a,1),\omega(1,a,2))$ or $(U_1(a),U_2(a))$ throughout the argument.
Both functions are continuous and convex on $[0,2]$.
For the matrix multiplication exponents, this follows from Lemma~\ref{lem:arithmetic_rank}, since subadditivity and homogeneity imply convexity.
For $U_1,U_2$, the nonconstant branches on this interval have derivatives $1-1/(4a^2)$ and $9/8-1/(2a^2)$, respectively. Each derivative increases from zero at the point where the branch meets the constant branch.

By Theorems~\ref{thm:main_formal_1} and~\ref{thm:main_formal_2},
\[
 \max\{2,1+a\}\le G(a)\le U_1(a),\qquad
 \max\{3,2+a\}\le H(a)\le U_2(a).
\]
In particular, $G(a)=2$ for $0\le a\le1/2$, $H(0)=3$ and $H(2)=4$.
Also $H(1)\le G(1)+1$. Indeed, partitioning the $n^2$ columns of the second matrix into $n$ groups of $n$ columns gives $\omega(1,1,2)\le\omega(1,1,1)+1$, and $U_2(1)=25/8\le U_1(1)+1=13/4$.

Define the convex functions
\[
 \begin{aligned}
 P_3(a)&:=H(a)-a,& Q_3(a)&:=G(a),\\
 P_4(a)&:=2G(a/2)-a,& Q_4(a)&:=H(a).
 \end{aligned}
\]
Fix $i\in\{3,4\}$. We have $P_i(0)=i>i-1=Q_i(0)$ and $P_i(1)\le Q_i(1)$, since $H(1)-1\le G(1)$ and $2G(1/2)-1=3\le H(1)$.
By continuity there is a $t\in(0,1]$ with $P_i(t)=Q_i(t)$. Define $M:=P_i(t)$.
For $0\le a\le2$ we have
\[
 \max\{P_i(a),Q_i(a)\}\ge\max\{i-a,i-2+a\}=i-1+|1-a|.
\]
If $M=i-1$, this forces $t=1$ and proves strict minimality.
Otherwise $M>i-1$. We have $P_3(2)=2$ and $P_4(2)\le2U_1(1)-2=5/2$, so $P_i(2)\le i-1<M$.
For $a<t$, convexity of $P_i$ on $[a,2]$ gives $P_i(a)>M$, since $t$ lies strictly between $a$ and $2$.
For $a>t$, convexity of $Q_i$ on $[0,a]$ gives $Q_i(a)>M$, since $Q_i(0)<M$.
Thus every solution in $(0,1]$ is a strict minimizer on $I_i$, proving uniqueness of both the solution and the minimizer.
On $(0,1]$ we have $P_4(a)=4-a$, giving the stated balancing equations.

For $(G,H)=(U_1,U_2)$ and $2/3<a<1$, substitution gives
\[
 Q_3(a)-P_3(a)=\frac{7a^2-4a-2}{8a},\qquad
 Q_4(a)-P_4(a)=\frac{17a^2-20a+4}{8a}.
\]
Each numerator is negative at $2/3$ and positive at $1$, so its larger root lies in $(2/3,1)$.
The quadratic formula gives $a_3$ and $a_4$, respectively.
Substitution gives $\wh f_3(a_3)=U_1(a_3)=(58+45\sqrt{2})/56$ and $\wh f_4(a_4)=4-a_4=(58-4\sqrt{2})/17$.
The decimal inequalities follow from $1.4142135<\sqrt{2}<1.4142136$, verified by squaring.
Finally, $f_i(a_i^*)\le f_i(a_i)$ by minimality and $f_i(a_i)\le\wh f_i(a_i)$ by Theorem~\ref{thm:main_formal_2}.
\end{proof}

\subsection{Tensor restrictions and descent}
\label{sec:tensor_restrictions_and_descent}

\begin{lemma}[The coefficient field]
\label{lem:coefficient_field}
Let $P$ be the prime subfield of $F$.
There is a countably infinite algebraic closure $K$ of $P$.
Every finite subset of $K$ lies in a finite extension of $P$.
For every positive integer $L$ with $L\cdot 1_K\ne0$, the field $K$ contains a primitive $L$th root of unity.
\end{lemma}
\begin{proof}
The elements of $P$ are ratios of integer multiples of $1_F$ with nonzero denominator, so $P$ is countable.
Starting with $K_0:=P$, enumerate the nonconstant polynomials over $K_j$ and adjoin a root of each in succession.
At each step choose a monic divisor of the current polynomial of least positive degree over the field constructed so far.
It is irreducible, so taking the quotient of the polynomial ring by this divisor gives a field in which the residue class of the variable is a root.
Indeed, every nonzero residue has a representative relatively prime to the divisor, and the Euclidean algorithm gives its inverse.
The powers of the variable below the degree of the divisor form a basis, so the extension is finite.
Let $K_{j+1}$ be the union of this increasing sequence of fields.

Every $K_j$ is countable, since each finite extension has finitely many coordinates over its base field and the construction takes countable unions.
Every finite subset of $K_{j+1}$ lies in a field obtained by adjoining finitely many of these roots to $K_j$.
Only finitely many elements of $K_j$ are needed to express the subset in terms of these roots and to write their original polynomials over $K_j$.
Induction on $j$ puts those coefficients in a finite extension of $P$.
Adjoining the finitely many roots then gives a finite extension of $P$, since products of basis elements span a tower.
Thus $K:=\bigcup_{j\ge0}K_j$ is algebraic over $P$ and has the asserted finite subset property.
Each polynomial over $K$ has its coefficients in some $K_j$, so every nonconstant polynomial has a root in $K$.
The field $K$ is infinite, since otherwise $1+\prod_{x\in K}(t-x)$ would have no root in $K$.

The polynomial $t^L-1$ splits over $K$ and has $L$ distinct roots, since its derivative $Lt^{L-1}$ is nonzero at every root.
For each prime $q$ dividing $L$, let $q^e$ be the largest power of $q$ dividing $L$. Then at most $L/q$ of these roots satisfy $t^{L/q}=1$.
Choose a root $\xi$ that does not satisfy this last equation.
Then $\xi^{L/q^e}$ has order $q^e$, since its $q^e$th power is one and its $q^{e-1}$st power is not.
Let $\zeta$ be the product of the chosen elements of prime power order. Then $\zeta^L=1$.
For each $q$, the power $\zeta^{L/q^e}$ has order $q^e$, since all other factors become one and $L/q^e$ is relatively prime to $q$. Thus $\zeta^d=1$ implies $q^e\mid d$ for each $q$, so $L\mid d$.
For $L=1$ take the root $1$.
\end{proof}

\begin{definition}[Tensors, restrictions and rank]
\label{def:matrix_tensor}
Over a field $H$, a tensor is a trilinear form in three finite lists of variables, called legs $X,Y,Z$.
We write $S\preceq T$ if three linear substitutions over $H$, one on each leg, turn $T$ into $S$.
We write $T\unrhd S$ if three such linear substitutions with coefficients in $H[\epsilon,\epsilon^{-1}]$ turn $T$ into a polynomial tensor in $\epsilon$ with constant coefficient $S$.
This is a polynomial degeneration.
A direct sum uses disjoint lists on all three legs.
In a tensor product the variables on each leg are indexed by pairs and the coefficients are multiplied.
Define
\[
 D_m:=\sum_{h=1}^m x_h y_h z_h,\qquad
 \langle l_1,l_2,l_3\rangle:=\sum_{i=1}^{l_1}\sum_{j=1}^{l_2}\sum_{k=1}^{l_3}x_{ij}y_{jk}z_{ki}.
\]
Write $T^{\oplus m}:=D_m\otimes T$ and $T^{\otimes0}:=D_1$.
For $T\ne0$, its rank $\rank_H(T)$ is the least $r$ such that $T\preceq D_r$, equivalently the least number of products of three linear forms summing to $T$.
Its asymptotic rank is
\[
 \widetilde R_H(T):=\inf_{d\ge1}\rank_H(T^{\otimes d})^{1/d}.
\]
A flattening is the coefficient matrix whose rows are indexed by one leg and whose columns are indexed by pairs on the other two legs.
\end{definition}

\begin{lemma}[Rank and the arithmetic exponent]
\label{lem:arithmetic_rank}
For a field $H$, nonnegative $a_1,a_2,a_3$ and real $N>1$, let $\mathsf{MM}(N):=\langle\lceil N^{a_1}\rceil,\lceil N^{a_2}\rceil,\lceil N^{a_3}\rceil\rangle$.
Then
\[
 \max_{i<j}(a_i+a_j)\le\omega_H(a_1,a_2,a_3)\le\log_N\widetilde R_H(\mathsf{MM}(N)),
 \qquad
 \omega_H(a_1,a_2,a_3)=\lim_{t\to\infty}\frac{\log \rank_H(\mathsf{MM}(e^t))}{t}.
\]
The exponent is invariant under permutations, homogeneous, subadditive, coordinatewise nondecreasing and continuous.
\end{lemma}
\begin{proof}
For $T:=\langle l_1,l_2,l_3\rangle$, each flattening has nonzero rows with disjoint supports, since two compatible indices on different legs determine the third.
A rank-one tensor has flattening rank at most one.
Hence $\rank_H(T)\ge\max_{i<j}l_i l_j$.

At each gate of a straight-line program, let $f_{uv}$ denote the component of bidegree $(u,v)$ of its polynomial $f$ in the two input matrices.
Addition and subtraction act componentwise, and multiplication satisfies
\[
 (fg)_{11}=f_{00}g_{11}+f_{11}g_{00}+f_{10}g_{01}+f_{01}g_{10}.
\]
The first two terms are scalar multiples of earlier bilinear components.
The last two terms are products of a linear form in each input.
Since the initial bilinear components vanish, all output entries lie in the span of at most two such products per multiplication gate.
Pairing each output with the corresponding $z_{ki}$ turns each product into one rank-one tensor.
This uses formal coefficients over $H$, including when $H$ is finite.
By the definition of the infimum, for each $\epsilon>0$ there is a program of cost $O(n^{\omega_H(a_1,a_2,a_3)+\epsilon})$. Thus $\rank_H(\mathsf{MM}(n))$ satisfies the same bound.
The flattening bound gives the asserted lower bound on the exponent.
Padding to $n=\lceil e^t\rceil$ and then letting $\epsilon$ decrease to zero gives
\[
 \limsup_{t\to\infty}\frac{\log \rank_H(\mathsf{MM}(e^t))}{t}\le\omega_H(a_1,a_2,a_3).
\]

Conversely, fix $N>1$ and $d\ge1$ and define $l_i:=\lceil N^{a_i}\rceil$.
Pairing the indices identifies $\mathsf{MM}(N)^{\otimes d}$ with $\langle l_1^d,l_2^d,l_3^d\rangle$.
Write $r:=\rank_H(\mathsf{MM}(N)^{\otimes d})$ and $B:=\max_{i<j}(l_i l_j)^d$, so $r\ge B$.
Equating coefficients of the third leg in a rank decomposition expresses the outputs as linear combinations of $r$ ordered products of two linear forms.
These identities hold for conformable blocks, since the first input always multiplies the second on the left.

For dimensions $l_1^{dh},l_2^{dh},l_3^{dh}$ recurse on this fixed scheme.
Each node uses $r$ block products and a fixed number of block additions and scalar multiplications on blocks with at most $B^{h-1}$ entries.
The arithmetic cost $W_h$ satisfies
\[
 W_0=1,\qquad W_h\le rW_{h-1}+O(B^{h-1}),\qquad W_h=O((h+1)r^h),
\]
where the last step follows by dividing by $r^h$ and summing, using $B\le r$.
Taking $h:=\lceil(\log_N n)/d\rceil$ permits zero padding in all dimensions.
The cost is $O((1+\log n)n^{(\log_N r)/d})$.
Absorb the logarithm into any positive exponent slack and take the infimum over $d$ to obtain $\omega_H(a_1,a_2,a_3)\le\log_N\widetilde R_H(\mathsf{MM}(N))$.
Taking $N=e^t$ and using $\widetilde R_H(\mathsf{MM}(N))\le \rank_H(\mathsf{MM}(N))$ gives the matching lower limit.

Permuting the three index sets permutes the tensor legs and possibly transposes the pairs of indices, which preserves rank.
Rescaling $t$ in the limit gives homogeneity for positive scalars, and the zero shape has rank one.
Shortening dimensions is a restriction.
For shapes $a,b$, the tensor for $a+b$ restricts from the product of the tensors for $a,b$ at the same scale, since $\lceil xy\rceil\le\lceil x\rceil\lceil y\rceil$ for $x,y>0$.
Multiplying rank decompositions proves subadditivity after taking the limit.
Finally let $v_i:=|a_i-b_i|$. Computing each entry by a dot product gives $\omega_H(v)\le\sum_i v_i$.
Since $a\le b+v$ and $b\le a+v$ coordinatewise, monotonicity and subadditivity give $|\omega_H(a)-\omega_H(b)|\le\sum_i v_i$.
\end{proof}

\begin{lemma}[Descent of rectangular exponents]
\label{lem:rectangular_descent}
Let $P,K$ be as in Lemma~\ref{lem:coefficient_field}.
For all nonnegative $a_1,a_2,a_3$ we have $\omega_F(a_1,a_2,a_3)\le\omega_K(a_1,a_2,a_3)$.
\end{lemma}
\begin{proof}
Fix $N>1$ and an exact rank decomposition of $\mathsf{MM}(N)$ from Lemma~\ref{lem:arithmetic_rank} over $K$ of length $r:=\rank_K(\mathsf{MM}(N))$.
All its coefficients lie in a finite extension $E/P$ by Lemma~\ref{lem:coefficient_field}.
Let $\eta_1=1,\eta_2,\ldots,\eta_d$ be a $P$-basis of $E$ and let $\phi:E\to P$ extract the first coordinate.
For every $h\ge1$, tensoring this decomposition gives $r^h$ terms over the same $E$.
For each term expand its three linear forms as $\sum_i \eta_i X_i,\sum_j \eta_j Y_j,\sum_k \eta_k Z_k$ with forms over $P$.
Applying $\phi$ coefficientwise gives
\[
 \sum_{i,j,k=1}^d \phi(\eta_i \eta_j \eta_k)X_iY_jZ_k.
\]
Since $\mathsf{MM}(N)^{\otimes h}$ has coefficients in $P$, applying $\phi$ to the sum fixes the target tensor.
Every decomposition over $P$ is valid over $F$, so $\rank_F(\mathsf{MM}(N)^{\otimes h})\le d^3r^h$.
Taking $h$th roots and letting $h$ tend to infinity gives $\widetilde R_F(\mathsf{MM}(N))\le r$.
Thus $\omega_F(a_1,a_2,a_3)\le\log_N \rank_K(\mathsf{MM}(N))$ by Lemma~\ref{lem:arithmetic_rank}.
Now let $N$ tend to infinity and apply the limit formula in the same lemma.
\end{proof}

\subsection{Asymptotic rank and multiplicative functions}

\begin{lemma}[Independent copies]
\label{lem:asymptotic_copies}
For nonzero tensors $S,T$ over $K$ and positive integers $m,h$ we have
\[
 \widetilde R_K(T)=\lim_{d\to\infty}\rank_K(T^{\otimes d})^{1/d},\qquad
 \widetilde R_K(T^{\otimes h})=\widetilde R_K(T)^h,\qquad
 \widetilde R_K(T^{\oplus m})=m\widetilde R_K(T).
\]
If $S\preceq T$, then $\widetilde R_K(S)\le\widetilde R_K(T)$. Moreover,
$\widetilde R_K(S\otimes T)\le\widetilde R_K(S)\widetilde R_K(T)$.
\end{lemma}
\begin{proof}
Restrictions compose and respect tensor products.
Expanding products of rank decompositions gives $\rank_K(S\otimes T)\le \rank_K(S)\rank_K(T)$.
For fixed $h$ write $d=qh+j$ with $0\le j<h$.
We have
\[
 \rank_K(T^{\otimes d})\le \rank_K(T^{\otimes h})^q\max_{0\le j<h}\rank_K(T^{\otimes j}).
\]
Taking $d$th roots gives an upper limit at most $\rank_K(T^{\otimes h})^{1/h}$ for each $h$.
The lower limit is at least the infimum in Definition~\ref{def:matrix_tensor}, proving the limit formula.
Taking the subsequence of multiples of $h$ proves the power identity.
Restriction monotonicity and the product inequality pass to the limit.
The first flattening of $D_m$ has $m$ independent rows, so $\rank_K(D_m)=m$ and $\widetilde R_K(D_m)=m$ by $D_m^{\otimes d}=D_{m^d}$ up to relabeling.

Define $r:=\rank_K(D_m\otimes T)$.
A nonzero coefficient of $T$ gives $D_1\preceq T$ by retaining its variables and rescaling one of them.
Thus $r\ge m$.
For any positive integer $l$ we have
\[
 D_l\otimes T\preceq D_{\lceil l/m\rceil}\otimes D_m\otimes T
 \preceq D_{r\lceil l/m\rceil},
\]
where the first step pads the number of copies and the last step uses the rank decomposition.
Define $l_0:=1$ and $l_{j+1}:=r\lceil l_j/m\rceil$.
Applying this restriction to one factor at a time gives
$T^{\otimes d}\preceq D_{l_j}\otimes T^{\otimes(d-j)}$ for $0\le j\le d$.
Since $l_{j+1}\le(r/m)l_j+r$ and $r/m\ge1$, induction gives $l_d\le(1+dr)(r/m)^d$.
Taking $d$th roots of $\rank_K(T^{\otimes d})\le l_d$ gives $m\widetilde R_K(T)\le \rank_K(D_m\otimes T)$.
Applying this to $m^h$ and $T^{\otimes h}$ yields
\[
 m^h\widetilde R_K(T)^h\le \rank_K((D_m\otimes T)^{\otimes h}).
\]
Take $h$th roots and pass to the limit. The reverse inequality follows from the product bound.
\end{proof}

\begin{lemma}[A multiplicative function attaining asymptotic rank]
\label{lem:rank_attainment}
For each nonzero tensor $T$ over $K$ there is a positive real-valued function $\lambda$ on all nonzero tensors over $K$ satisfying
\[
 \lambda(T)=\widetilde R_K(T),\qquad
 \lambda(D_m)=m,\qquad
 \lambda(S\otimes U)=\lambda(S)\lambda(U),\qquad
 S\preceq U\ \Longrightarrow\ \lambda(S)\le\lambda(U).
\]
For every such function, $\lambda(S^{\oplus m})=m\lambda(S)$ and $1\le\lambda(S)\le\widetilde R_K(S)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:coefficient_field}, the nonzero finite coefficient arrays over $K$ form a countable set.
List them as $T_1,T_2,\ldots$ with $T_1=T$.
For $m\ge1$ and $x\in\mathbb Z_{\ge0}^m$ define
\[
 T(x):=\bigotimes_{i=1}^m T_i^{\otimes x_i},\qquad
 f_m(x):=\log\widetilde R_K(T(x)),\qquad h_i:=\log\widetilde R_K(T_i).
\]
Let $e_i$ be the $i$th unit vector and set $\Delta_i f_m(x):=f_m(x+e_i)-f_m(x)$.
By Lemma~\ref{lem:asymptotic_copies} we have $0\le\Delta_i f_m(x)\le h_i$, since $D_1\preceq T_i$ and tensoring by $T_i$ increases asymptotic rank by a factor at most $\widetilde R_K(T_i)$.

Choose an integer $L_m\ge m^2(1+\sum_{i=2}^m h_i)$.
Let $B_m$ consist of the integer vectors with $0\le x_1<L_m$ and $0\le x_i<m$ for $2\le i\le m$.
Define
\[
 b_{m,i}:=\frac{1}{|B_m|}\sum_{x\in B_m}\Delta_i f_m(x).
\]
For every fixed choice $x'$ of the last $m-1$ coordinates we have
\[
 \sum_{j=0}^{L_m-1}\Delta_1 f_m(j,x')
 =f_m(L_m,x')-f_m(0,x')
 \ge L_m h_1-(m-1)\sum_{i=2}^m h_i,
\]
where the first step telescopes, and the last step uses the power identity for $T_1$ and the product bound on the remaining factors.
Dividing by $L_m$ and averaging over $x'$ gives $h_1-1/m\le b_{m,1}\le h_1$.
Since $0\le b_{m,i}\le h_i$, choose a subsequence of $m$ tending to infinity along which each fixed coordinate converges to a limit $b_i$.
Indeed, take nested convergent subsequences for coordinates $1,2,\ldots$ and then their diagonal.
In particular $b_1=h_1$.

For a fixed nonnegative integer vector $v$ of finite support, append zeros as necessary and write $|v|_1:=\sum_i v_i$.
Translating $B_m$ by $v$ removes at most $|v|_1|B_m|/m$ points and adds the same number, since a unit shift in any coordinate replaces at most a $1/m$ fraction of the box.
The common points cancel, so
\[
 |\frac1{|B_m|}\sum_{x\in B_m}\Delta_i f_m(x+v)-b_{m,i}|
 \le h_i |v|_1/m.
\]
For any fixed nonnegative integer vector $u$ of finite support, telescope $f_m(x+u)-f_m(x)$ along a path of $|u|_1$ unit steps.
Each step in direction $i$ starts at $x+v$ for a fixed partial sum $v$ of the steps, so its average tends to $b_i$.
Along the chosen subsequence this gives
\[
 \lim_{m\to\infty}\frac1{|B_m|}\sum_{x\in B_m}(f_m(x+u)-f_m(x))=\sum_i u_i b_i.
\]

If $T(u)\preceq T(w)$, then $T(x+u)\preceq T(x+w)$ by tensoring with $T(x)$ and regrouping.
Averaging and taking limits gives $\sum_i u_i b_i\le\sum_i w_i b_i$.
Set $\lambda(T_i):=\exp(b_i)$.
Using unit vectors gives restriction monotonicity, and using both directions for $T_i\otimes T_j=T_k$ gives $b_i+b_j=b_k$.
If $T_i=D_l$, then $\Delta_i f_m(x)=\log l$ for every $m\ge i$ by Lemma~\ref{lem:asymptotic_copies}.
This proves normalization, and $b_1=h_1$ gives attainment.

Finally $S^{\oplus m}=D_m\otimes S$ gives the copy identity.
The restrictions $D_1\preceq S$ and $S^{\otimes d}\preceq D_{\rank_K(S^{\otimes d})}$ give $1\le\lambda(S)$ and $\lambda(S)^d\le \rank_K(S^{\otimes d})$.
Taking $d$th roots and the infimum proves the last bound.
\end{proof}

\subsection{Characteristic-independent separation}
\label{sec:finite_separation}

\begin{definition}[Dot tensors and matched sectors]
\label{def:dot_sectors}
Identify $X,Y,Z$ with $1,2,3$, respectively.
For distinct legs $i,j,k$ and a positive integer $q$, the dot tensor with scalar leg $i$ is
\[
 B_i(q):=x^{(i)}_0\sum_{v=1}^q x^{(j)}_v x^{(k)}_v.
\]
A sum $A=\sum_{h=1}^M A_h$ consists of matched sectors sharing leg $i$ if the variable lists on each of $j,k$ are disjoint for different $h$, while the variables on leg $i$ may overlap.
A Laurent weight $w$ on a variable means multiplication by $\epsilon^w$.
\end{definition}

\begin{lemma}[Dot exponents and degenerations]
\label{lem:dot_exponents}
Let $\lambda$ be a positive function on nonzero tensors over $K$ satisfying the normalization, multiplicativity and restriction monotonicity in Lemma~\ref{lem:rank_attainment}. For each leg $i$, define $\rho_i:=\log_2\lambda(B_i(2))$.
Then $0\le \rho_i\le1$ and
\[
 \lambda(B_i(q))=q^{\rho_i},\qquad
 \lambda(\langle l_1,l_2,l_3\rangle)=l_1^{\rho_Y}l_2^{\rho_Z}l_3^{\rho_X}.
\]
If $T\unrhd S$ and $S\ne0$, then $\lambda(S)\le\lambda(T)$.
\end{lemma}
\begin{proof}
We have $D_1\preceq B_i(q)\preceq D_q$ by deleting terms or identifying the variables on the scalar leg.
Hence $0\le \rho_i\le1$.
Pairing indices gives $B_i(q)^{\otimes N}=B_i(q^N)$ up to renaming.
For $h:=\lfloor N\log_2 q\rfloor$ we have
\[
 2^{h\rho_i}\le\lambda(B_i(q))^N\le 2^{(h+1)\rho_i},
\]
by shortening the dot products of lengths $q^N$ and $2^{h+1}$.
Taking $N$th roots and passing to the limit gives the first identity.
The row, inner and column indices occur on $XZ,XY,YZ$, respectively, so
$\langle l_1,l_2,l_3\rangle=B_Y(l_1)\otimes B_Z(l_2)\otimes B_X(l_3)$ up to renaming.
This proves the second identity.

Suppose the transformed tensor is polynomial in $\epsilon$ of degree at most $D$ with constant term $S$.
Its $N$th tensor power has degree at most $ND$ and constant term $S^{\otimes N}$.
Evaluate at $ND+1$ distinct nonzero elements of $K$, which exist by Lemma~\ref{lem:coefficient_field}.
Each evaluation is a restriction of $T^{\otimes N}$ since the Laurent substitutions are defined at nonzero points.
Evaluation on polynomials of degree at most $ND$ is invertible, since a polynomial vanishing at these points is divisible by all their distinct linear factors and both spaces have dimension $ND+1$.
Thus the constant term is a linear combination of the evaluations.
Absorb each scalar in one leg of its copy and identify corresponding variables across the copies.
This gives
\[
 S^{\otimes N}\preceq (T^{\otimes N})^{\oplus(ND+1)},\qquad
 \lambda(S)^N\le(ND+1)\lambda(T)^N
\]
by Lemma~\ref{lem:rank_attainment}.
Taking $N$th roots and letting $N$ tend to infinity proves the claim.
\end{proof}

\begin{lemma}[Finite separation over $K$]
\label{lem:finite_separation}
Let $M\ge1$ be an integer.
Suppose $A=\sum_{h=1}^M A_h$ consists of matched sectors $A_h\in X\otimes Y_h\otimes Z_h$ sharing leg $X$.
There is an integer $L\le5M$ such that
\begin{equation}
\label{eq:finite_separation}
 A^{\oplus L}\unrhd\bigoplus_{h=1}^M(A_h\otimes B_X(M)).
\end{equation}
Each output summand has its own copy of $X$. The same conclusion holds for any choice of shared leg.
\end{lemma}
\begin{proof}
Choose $L\in\{3M-2,3M-1\}$ with $L\cdot1_K\ne0$.
Consecutive integers cannot both vanish in a field, and $3(M-1)<L\le5M$.
Let $\zeta$ be a primitive $L$th root of unity from Lemma~\ref{lem:coefficient_field}.
Write $A=\sum_{h,a,b,c}c_{h,a,b,c}x_a y_{h,b}z_{h,c}$.
For each copy $r=0,\ldots,L-1$ make the substitutions
\begin{align*}
 x_a^{(r)}&\mapsto\sum_{g=1}^M\zeta^{2rg}X_{a,g},\\
 y_{h,b}^{(r)}&\mapsto\sum_{u=1}^M\zeta^{r(u-h)}Y_{h,b,u},\\
 z_{h,c}^{(r)}&\mapsto L^{-1}\sum_{v=1}^M\zeta^{r(-v-h)}Z_{h,c,v}.
\end{align*}
The first substitution is independent of $h$, and the other two use disjoint variables for different $h$.
For $d:=u-v+2(g-h)$ the scalar multiplying $c_{h,a,b,c}$ is $L^{-1}\sum_{r=0}^{L-1}\zeta^{rd}$.
It is one if $L$ divides $d$ and zero otherwise, since in the latter case multiplication by $1-\zeta^d\ne0$ gives zero.
As $|d|\le3(M-1)<L$, the surviving terms have $d=0$ as an integer.

Give $X_{a,g},Y_{h,b,u},Z_{h,c,v}$ Laurent weights $g^2,hu-h^2,-hv$, respectively.
On a surviving term we have
\[
 g^2+hu-h^2-hv=g^2-2h(g-h)-h^2=(g-h)^2,
\]
where the first step uses $u-v=-2(g-h)$ and the last step expands the square.
The weights are integer exponents in every characteristic, including characteristic two.
The constant term therefore has $g=h$ and $u=v$, giving
\[
 \sum_{h,a,b,c,u}c_{h,a,b,c}X_{a,h}Y_{h,b,u}Z_{h,c,u}.
\]
The index $h$ separates all three lists and $u$ is the dot index, proving Eq.~\eqref{eq:finite_separation}.
Relabeling the legs proves the remaining cases.
\end{proof}

\definecolor{tensorOrange}{HTML}{FF8C00}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=.69,>=stealth,font=\footnotesize,line join=round,
    every node/.style={inner sep=1.2pt}]
  \newcommand{\sectorblock}[5]{\begin{scope}[shift={({#1},{#2})},draw=#4,line width=.65pt]
      \filldraw[fill=#4,fill opacity=.24] (0,.92)--(.47,1.23)--({#3+.47},1.23)--(#3,.92)--cycle;
      \filldraw[fill=#4,fill opacity=.6] (#3,0)--({#3+.47},.31)--({#3+.47},1.23)--(#3,.92)--cycle;
      \filldraw[fill=#4,fill opacity=.10] (0,0) rectangle (#3,.92);
      \node[text=black] at ({.5*#3},.46) {$A_{#5}$};
    \end{scope}}
  \foreach \leftedge in {0,11.72}{
    \begin{scope}[shift={(\leftedge,0)}]
      \draw[black,draw opacity=.30,line width=.45pt,dash pattern=on 1.8pt off .8pt]
        (0,0)--(2.85,0)--(4.26,.93)--(4.26,3.69)--(1.41,3.69)--(0,2.76)--cycle
        (0,2.76)--(2.85,2.76)--(4.26,3.69) (2.85,0)--(2.85,2.76);
    \end{scope}}
  \foreach \h/\col in {3/tensorOrange,2/tensorGreen,1/tensorBlue}{
    \sectorblock{(\h-1)*.47}{(\h-1)*1.23}{2.85}{\col}{\h}
    \sectorblock{11.72+(\h-1)*1.42}{(\h-1)*1.23}{.95}{\col}{\h}
    \draw[\col,<->] ({13.13+.95*(\h-1)},4.03)--++(.95,0)
      node[midway,above=1pt,text=black] {$X_{\h}$};
  }
  \draw[<->] (1.41,4.03)--(4.26,4.03) node[midway,above=1pt] {$X$};
  \begin{scope}[shift={(6.60,0)},x=.41cm,y=.41cm]
    \foreach \a/\col in {0/tensorBlue,1/tensorGreen,2/tensorOrange}{
      \fill[\col,fill opacity=.09] (3*\a,6-3*\a) rectangle ++(3,3);
      \pgfmathtruncatemacro{\idx}{\a+1}
      \node[font=\scriptsize] at (3*\a+1.5,10.05) {$h=\idx$};
      \node[font=\scriptsize] at (-1.68,7.5-3*\a) {$g=\idx$};
      \foreach \b in {1,2,3}
        \fill[\col] (3*\a+\b-.5,9-3*\a-\b+.5) circle[radius=1.95pt];
    }
    \foreach \a in {1,2,4,5,7,8}
      \draw[draw opacity=.24,line width=.4pt] (\a,0)--(\a,9) (0,\a)--(9,\a);
    \foreach \a in {0,3,6,9}
      \draw[line width=.5pt] (\a,0)--(\a,9) (0,\a)--(9,\a);
    \foreach \a/\b in {3/6,2/5,6/3,5/2}
      \draw[line width=.78pt] (\a+.26,\b+.26)--(\a+.74,\b+.74)
                             (\a+.26,\b+.74)--(\a+.74,\b+.26);
  \end{scope}
  \draw[->,line width=.68pt] (4.36,1.845)--(5.20,1.845);
  \draw[->,line width=.68pt] (10.52,1.845)--(11.59,1.845) node[midway,above=1pt] {$[\epsilon^0]$};
\end{tikzpicture}
\caption{Tensor separation in Lemma~\ref{lem:finite_separation} for $M=3$.
  The sectors $A_h\in X\otimes Y_h\otimes Z_h$ share $X$. In block $(g,h)$, the Fourier sum keeps entry $(u,v)$ when $u-v+2(g-h)=0$.
  Taking the constant term removes the four crosses of weight one. The nine dots with $g=h$ and $u=v$ give the three disjoint summands $A_h\otimes B_X(3)$.}
\label{fig:finite_separation}
\end{figure}

\begin{lemma}[A sum of powers for matched sectors]
\label{lem:matched_power_sum}
Let $\lambda,\rho_i$ be as in Lemma~\ref{lem:dot_exponents}, with $\rho_i>0$.
If $T\unrhd\sum_{h=1}^d T_h$ for nonzero matched sectors sharing leg $i$, then
\[
 \lambda(T)^{1/\rho_i}\ge\sum_{h=1}^d\lambda(T_h)^{1/\rho_i}.
\]
\end{lemma}
\begin{proof}
Define $S:=\sum_h T_h$ and fix nonnegative integers $s_1,\ldots,s_d$ with sum $N\ge1$.
Expand $S^{\otimes N}$ into words of length $N$ in the sectors.
Distinct words use disjoint variables on each unshared leg, since they differ in at least one position.
Keep the $M_N:=N!/\prod_h s_h!$ words with these multiplicities by setting the other variables on one unshared leg to zero.
Their sum $A$ is a restriction of $S^{\otimes N}$.
Each word is individually equivalent to $U:=\bigotimes_h T_h^{\otimes s_h}$ by permuting positions.
After applying Lemma~\ref{lem:finite_separation}, all legs are disjoint across words, so these permutations can be made independently.
The resulting tensor is $(U\otimes B_i(M_N))^{\oplus M_N}$.

Using Lemmas~\ref{lem:rank_attainment} and~\ref{lem:dot_exponents}, we have
\[
 M_N^{1+\rho_i}\prod_h\lambda(T_h)^{s_h}
 =\lambda((U\otimes B_i(M_N))^{\oplus M_N})
 \le L\lambda(A)\le5M_N\lambda(T)^N,
\]
where the first step uses the copy identity and the dot exponent, the second step uses Eq.~\eqref{eq:finite_separation}, and the last step uses $L\le5M_N$, $A\preceq S^{\otimes N}$ and $T\unrhd S$.
Divide by $M_N$ and raise to the power $1/\rho_i$.
Summing over the at most $(N+1)^d$ multiplicity vectors gives
\[
 (\sum_h\lambda(T_h)^{1/\rho_i})^N
 =\sum_{s_1+\cdots+s_d=N}\frac{N!}{\prod_h s_h!}\prod_h\lambda(T_h)^{s_h/\rho_i}
 \le (N+1)^d5^{1/\rho_i}\lambda(T)^{N/\rho_i}.
\]
Taking $N$th roots and letting $N$ tend to infinity proves the inequality.
\end{proof}

\subsection{Convolution constructions}
\label{sec:convolution_constructions}

\begin{definition}[Convolution tensors]
\label{def:conv_tensors}
For distinct legs $i,j,k$ and positive integers $r,s$ define
\[
 C_{ij}(r,s):=\sum_{u=0}^{r-1}\sum_{v=0}^{s-1}x^{(i)}_u x^{(j)}_v x^{(k)}_{u+v}.
\]
The lists on legs $i,j$ are the coefficients of polynomials of degrees below $r,s$, respectively.
The variables on leg $k$ pair with the coefficients of their product.
\end{definition}

\begin{lemma}[Rank of a convolution tensor]
\label{lem:convolution_rank}
For all $r,s\ge1$ we have $\rank_K(C_{ij}(r,s))=r+s-1$.
\end{lemma}
\begin{proof}
The output flattening has $r+s-1$ nonzero rows with disjoint supports, one for each sum $u+v$.
Each rank-one term contributes at most one to the flattening rank.
Conversely, evaluate the two inputs at $r+s-1$ distinct elements of $K$ and multiply the evaluations pointwise.
The product has degree below $r+s-1$, so its coefficients are linear combinations of these values by the evaluation argument in Lemma~\ref{lem:dot_exponents}.
Pairing the coefficients with the output variables gives a decomposition of length $r+s-1$.
\end{proof}

\begin{lemma}[Convolution constructions over $K$]
\label{lem:convolution_constructions}
For every choice of distinct legs $i,j,k$ and positive integers $r,s,m$, the following hold.
\begin{enumerate}
\item[(a)] If $s\ge2$, then $C_{ij}(r,s)\otimes B_i(2)$ degenerates to matched sectors $C_{ij}(r,s+1)$ and $C_{ij}(r,s-1)$ sharing leg $i$.
\item[(b)] $C_{ij}(r,3s+r-1)$ degenerates to two sectors $C_{ij}(r,s)$ and one sector $C_{ik}(r,s)$ sharing leg $i$.
\item[(c)] $C_{ij}(mr,ms)\unrhd C_{ij}(r,s)^{\oplus m}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Proof of Part (a).}
The source computes $(f,(a,b))\mapsto(fa,fb)$, where $\deg f<r$ and $\deg a,\deg b<s$.
For pairs of polynomials of degree at most $e$, set
\[
 p:=a+tb,\qquad p_{e+1}:=[t^{e+1}]p,\qquad h:=b-p_{e+1}t^e.
\]
Since $p_{e+1}=[t^e]b$, the new coordinates have $\deg p\le e+1$ and $\deg h<e$.
The inverse is $b=h+p_{e+1}t^e$ and $a=p-tb$, whose top degree cancels.
Use $e=s-1$ on the inputs and $e=r+s-2$ on the outputs.
Writing $f_{r-1}:=[t^{r-1}]f$, we have $[t^{r+s-1}](fp)=f_{r-1}p_s$.
Thus the output coordinates are
\[
 fp,\qquad fb-f_{r-1}p_s t^{r+s-2}=fh+p_s t^{s-1}(f-f_{r-1}t^{r-1}).
\]
Give $h$ weight $-1$ and the variables paired with the second output weight $1$.
The cross term has weight one and the constant term is $(fp,fh)$ with the same $f$ on both sectors.

\textbf{Proof of Part (b).}
Partition the two lists into the index intervals given by
\[
\begin{array}{c|ccc}
 &\text{first}&\text{middle}&\text{last}\\ \hline
 j &[0,s-1]&[s,2s+r-2]&[2s+r-1,3s+r-2]\\
 k &[0,s+r-2]&[s+r-1,2s+r-2]&[2s+r-1,3s+2r-3]
\end{array}
\]
Give the middle input weight $1$, the middle output weight $-1$, and all other variables weight zero.
The output index is the second input index plus an integer from $0$ to $r-1$.
Thus the first and last input intervals reach only their corresponding output intervals, giving two copies of $C_{ij}(r,s)$ after shifting the indices.
Terms from the middle input to an outer output have weight one.
The remaining middle sector is
\[
 \sum_{u=0}^{r-1}\sum_{v=0}^{s-1}x^{(i)}_{r-1-u}x^{(j)}_{s+u+v}x^{(k)}_{s+r-1+v}.
\]
Indeed, the middle output index $s+r-1+v$ and the first input index $r-1-u$ force the second input index $s+u+v$.
Putting $a:=r-1-u$ and $b:=s-1-v$ gives indices $a,2s+r-2-(a+b),2s+r-2-b$.
Reversing the middle lists on $j,k$ therefore gives $C_{ik}(r,s)$ without changing the common input on $i$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=.71,>=stealth,font=\footnotesize,line join=round,
    every node/.style={inner sep=1pt}]
  \begin{scope}[x=.38cm,y=-.38cm]
    \foreach \x/\y/\dx/\dy/\col in {0/0/3/5/tensorBlue,3/5/5/3/tensorGreen,8/8/3/5/tensorOrange}
      \fill[\col,fill opacity=.09] (\x,\y) rectangle ++(\dx,\dy);
    \foreach \x in {1,...,10} \draw[draw opacity=.24,line width=.4pt] (\x,0)--(\x,13);
    \foreach \y in {1,...,12} \draw[draw opacity=.24,line width=.4pt] (0,\y)--(11,\y);
    \foreach \x in {0,3,8,11} \draw[line width=.45pt] (\x,0)--(\x,13);
    \foreach \y in {0,5,8,13} \draw[line width=.45pt] (0,\y)--(11,\y);
    \foreach \q in {0,1,2}\foreach \u in {0,1,2}{
      \fill[tensorBlue] (\q+.5,\q+\u+.5) circle[radius=1.85pt];
      \fill[tensorGreen] (5+\q-\u+.5,5+\q+.5) circle[radius=1.85pt];
      \fill[tensorOrange] (8+\q+.5,8+\q+\u+.5) circle[radius=1.85pt];
    }
    \foreach \v/\w in {3/3,3/4,4/4,6/8,7/8,7/9}
      \draw[line width=.78pt] (\v+.26,\w+.26)--(\v+.74,\w+.74)
                             (\v+.26,\w+.74)--(\v+.74,\w+.26);
    \foreach \a/\range in {1.5/0--2,5.5/3--7,9.5/8--10} \node at (\a,-1.02) {\range};
    \foreach \b/\range in {2.5/0--4,6.5/5--7,10.5/8--12} \node[left=1pt] at (0,\b) {\range};
    \node at (-1.62,-1.02) {$k\backslash j$};
  \end{scope}
  \draw[->,line width=.68pt] (4.43,-2.47)--(5.56,-2.47) node[midway,above=1pt] {$[\epsilon^0]$};
  \node at (10.18,.25) {$f(t)=f_0+f_1t+f_2t^2$};
  \draw (10.18,-.08)--(10.18,-.35);
  \draw[->] (10.18,-.35)--(6.76,-.35)--(6.76,-.85);
  \draw[->] (10.18,-.35)--(10.18,-1.42);
  \draw[->] (10.18,-.35)--(13.60,-.35)--(13.60,-.85);
  \foreach \cx/\nx/\ny/\col/\leg in {6.76/3/5/tensorBlue/j,10.18/5/3/tensorGreen/k,13.60/3/5/tensorOrange/j}{
    \begin{scope}[shift={(\cx,-2.47)},x=.58cm,y=-.58cm,shift={(-.5*\nx,-.5*\ny)}]
      \foreach \q in {0,1,2}\foreach \u in {0,1,2}{
        \pgfmathtruncatemacro{\x}{\q+(\nx>3)*\u}
        \pgfmathtruncatemacro{\y}{\q+(\ny>3)*\u}
        \fill[\col,fill opacity=.13] (\x,\y) rectangle ++(1,1);
        \node at (\x+.5,\y+.5) {$f_{\u}$};
      }
      \foreach \x in {1,...,\nx} \draw[\col,draw opacity=.60,line width=.4pt] (\x,0)--(\x,\ny);
      \foreach \y in {1,...,\ny} \draw[\col,draw opacity=.60,line width=.4pt] (0,\y)--(\nx,\y);
      \draw[\col,line width=.72pt] (0,0) rectangle (\nx,\ny);
    \end{scope}
    \node at (\cx,-4.55) {$C_{i\leg}(3,3)$};
  }
\end{tikzpicture}
\caption{Polynomial convolution in Lemma~\ref{lem:convolution_constructions}(b) for $r=s=3$.
  The entry in row $u+v$ and column $v$ of $C_{ij}(3,11)$ is $f_u$. The six crosses have weight one and vanish in the constant term.
  Reversing the two middle lists gives $C_{ik}(3,3)$ between two copies of $C_{ij}(3,3)$. All three sectors share the polynomial $f$ on leg $i$.}
\label{fig:convolution_sectors}
\end{figure}

\textbf{Proof of Part (c).}
Choose distinct $\xi_1,\ldots,\xi_m\in K$ by Lemma~\ref{lem:coefficient_field} and define $P_m(t):=\prod_{h=1}^m(t-\xi_h)$.
Write the inputs as
\[
 f=\sum_{a=0}^{r-1}F_a P_m^a,\qquad
 g=\sum_{b=0}^{s-1}G_b P_m^b,\qquad \deg F_a,\deg G_b<m.
\]
These are invertible linear coordinates since $t^d P_m^a$ for $0\le d<m$ has leading term $t^{ma+d}$, giving each required leading degree exactly once.
Use the same coordinates on the product, padding to length $m(r+s)$ with a zero coefficient.
Write $F_aG_b=Q_{ab}+P_m R_{ab}$ by division, where $\deg Q_{ab},\deg R_{ab}<m$ since $\deg(F_aG_b)\le2m-2$.
Keep the output blocks $H_c$ for $0\le c<r+s-1$.
Give $F_a,G_b$ weights $-a,-b$ and the variables paired with $H_c$ weight $c$.
The two contributions to this block are
\[
 H_c=\sum_{a+b=c}Q_{ab}+\epsilon\sum_{a+b=c-1}R_{ab}.
\]
At $\epsilon=0$ evaluation at each root gives
\[
 H_c(\xi_h)=\sum_{a+b=c}F_a(\xi_h)G_b(\xi_h),\qquad 1\le h\le m.
\]
Evaluation at the $m$ distinct points is invertible on every block of length $m$.
Thus all three lists split into $m$ independent copies of $C_{ij}(r,s)$, even when $m\cdot1_K=0$.
\end{proof}

\subsection{Discrete and homogeneous convolution profiles}

\begin{lemma}[Discrete convolution profiles]
\label{lem:discrete_convolution}
Let $\lambda,\rho_i$ be as in Lemma~\ref{lem:dot_exponents}.
For distinct legs $i,j,k$ and positive integers $r,s,m$ define $f_{ij}(r,s):=\lambda(C_{ij}(r,s))$.
These functions are nondecreasing in each coordinate and satisfy
\[
 \min\{r,s\}\le f_{ij}(r,s)=f_{ji}(s,r)\le r+s-1,\qquad
 f_{ij}(mr,ms)\ge m f_{ij}(r,s).
\]
If $\rho_i>0$, then $f_{ij}(r,s)^{1/\rho_i}$ is discretely concave in $s$ and
\begin{equation}
\label{eq:convolution_tripling}
 f_{ij}(r,3s+r-1)^{1/\rho_i}\ge 2f_{ij}(r,s)^{1/\rho_i}+f_{ik}(r,s)^{1/\rho_i}.
\end{equation}
\end{lemma}
\begin{proof}
Shortening either input is a restriction. By Definition~\ref{def:conv_tensors}, $C_{ij}(r,s)=C_{ji}(s,r)$ after exchanging the summation indices.
By Lemma~\ref{lem:convolution_constructions}(c) and Lemmas~\ref{lem:dot_exponents} and~\ref{lem:rank_attainment},
\[
 f_{ij}(mr,ms)\ge\lambda(C_{ij}(r,s)^{\oplus m})=m f_{ij}(r,s).
\]
Since $f_{ij}(1,1)=1$, taking $m=\min\{r,s\}$ copies of $C_{ij}(1,1)$ proves the lower bound by monotonicity.
The upper bound follows from $\lambda(C_{ij}(r,s))\le \rank_K(C_{ij}(r,s))$ and Lemma~\ref{lem:convolution_rank}.

Suppose $\rho_i>0$. Define $H(s):=f_{ij}(r,s)^{1/\rho_i}$ for $s\ge1$. For $s\ge2$ we have
\[
 2H(s)=\lambda(C_{ij}(r,s)\otimes B_i(2))^{1/\rho_i}\ge H(s+1)+H(s-1),
\]
where the first step uses multiplicativity and $\lambda(B_i(2))=2^{\rho_i}$, and the last step applies Lemma~\ref{lem:matched_power_sum} to the sectors in Lemma~\ref{lem:convolution_constructions}(a).
Thus successive differences are nonincreasing.
Applying Lemma~\ref{lem:matched_power_sum} to Lemma~\ref{lem:convolution_constructions}(b) gives Eq.~\eqref{eq:convolution_tripling}.
\end{proof}

\begin{lemma}[Homogeneous convolution profiles]
\label{lem:scaled_convolution}
Let $f_{ij}$ be as in Lemma~\ref{lem:discrete_convolution} and suppose $\rho_1,\rho_2,\rho_3>0$.
For positive rational $r,s$ define
\[
 g_{ij}(r,s):=\sup_{q>0:\ qr,qs\in\mathbb Z_{>0}}\frac{f_{ij}(qr,qs)}q.
\]
These functions have unique continuous extensions to positive real pairs.
They are nondecreasing in each coordinate, homogeneous of degree one, and satisfy
\[
 \min\{r,s\}\le g_{ij}(r,s)=g_{ji}(s,r)\le r+s.
\]
For every choice of distinct $i,j,k$ and fixed $r>0$, the function $g_{ij}(r,s)^{1/\rho_i}$ is concave in $s$ and
\begin{equation}
\label{eq:scaled_tripling}
 g_{ij}(r,3s+r)^{1/\rho_i}\ge2g_{ij}(r,s)^{1/\rho_i}+g_{ik}(r,s)^{1/\rho_i}.
\end{equation}
\end{lemma}
\begin{proof}
The bounds and symmetry follow by dividing the corresponding bounds of Lemma~\ref{lem:discrete_convolution} by $q$ and taking suprema.
For rational $d>0$, changing the scale from $q$ to $qd$ gives $g_{ij}(dr,ds)=d g_{ij}(r,s)$.

For any finite list of profiles and rational pairs, choose an admissible scale $q_l$ for each value within $\delta>0$ of its supremum.
Each $q_l$ is rational since $q_l r$ is an integer and $r$ is rational.
Choose a positive integer $q$ divisible by all numerators of the $q_l$ in lowest terms.
Then $q/q_l$ is a positive integer, so Lemma~\ref{lem:discrete_convolution} gives
\[
 \frac{f_{ij}(qr,qs)}q\ge\frac{f_{ij}(q_l r,q_l s)}{q_l}>g_{ij}(r,s)-\delta
\]
at every listed pair with its assigned scale.
Consequently, as $\delta$ decreases to zero the values at the common scale converge simultaneously to their suprema.
Monotonicity at a common scale proves coordinatewise monotonicity of $g_{ij}$.

For positive rationals $x<z<y$, define $\eta:=(y-z)/(y-x)$ and take a common scale for $(r,x),(r,z),(r,y)$.
The average of the successive differences of $f_{ij}(qr,\cdot)^{1/\rho_i}$ from $qx$ to $qz$ is at least the average from $qx$ to $qy$.
It follows that
\[
 (\frac{f_{ij}(qr,qz)}q)^{1/\rho_i}
 \ge\eta(\frac{f_{ij}(qr,qx)}q)^{1/\rho_i}
 +(1-\eta)(\frac{f_{ij}(qr,qy)}q)^{1/\rho_i}.
\]
Passing to the simultaneous limit gives rational concavity.
For Eq.~\eqref{eq:scaled_tripling}, take a common scale for the three values.
Since $q(3s+r)\ge3qs+qr-1$, monotonicity and Eq.~\eqref{eq:convolution_tripling} give the required inequality after division by $q^{1/\rho_i}$ and passage to the limit.

For two positive rational pairs, monotonicity and homogeneity give
\[
 \min\{r'/r,s'/s\}\le\frac{g_{ij}(r',s')}{g_{ij}(r,s)}\le\max\{r'/r,s'/s\}.
\]
Indeed, multiplying $(r,s)$ by the two extreme ratios bounds $(r',s')$ coordinatewise from below and above.
Along any rational sequence approaching a positive pair the ratios tend to one between any two sufficiently late terms.
The values are bounded and hence form a Cauchy sequence.
Interleaving two sequences shows that the limit is independent of the approximating sequence.
The ratio bounds pass to these limits and give continuity.
Approximating the positive arguments and scale factors by rationals proves the asserted identities and inequalities over the reals.
\end{proof}

\subsection{The angular constraint}
\label{sec:angular_constraint}

\begin{lemma}[Common slopes]
\label{lem:common_conv_slopes}
Let $g_{ij}$ be as in Lemma~\ref{lem:scaled_convolution}.
Fix $i$ and let $j,k$ be the other two legs.
Define $P(s):=g_{ij}(1,s)^{1/\rho_i}$ and $Q(s):=g_{ik}(1,s)^{1/\rho_i}$.
There exist $L_i>0$ and $c_{ij},c_{ik}\ge0$ with $c_{ij}+c_{ik}\le1$ such that, for $v>u>0$,
\[
 \begin{aligned}
 L_i u&\le P(u)\le L_i(u+c_{ij}),& P(v)-P(u)&\ge L_i(v-u),\\
 L_i u&\le Q(u)\le L_i(u+c_{ik}),& Q(v)-Q(u)&\ge L_i(v-u).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Each $H\in\{P,Q\}$ is positive, nondecreasing and concave by Lemma~\ref{lem:scaled_convolution}.
It has a finite nonnegative limit at zero.
For $0<u<v$, applying concavity between $x$ and $v$ with $0<x<u$ and letting $x$ decrease to zero gives $H(u)\ge(u/v)H(v)$.
Thus $H(s)/s$ is nonincreasing and has a finite nonnegative limit at infinity.
Write $L_P,L_Q$ for the two limits.
By Eq.~\eqref{eq:scaled_tripling},
\[
 P(3s+1)\ge2P(s)+Q(s),\qquad Q(3s+1)\ge2Q(s)+P(s).
\]
Dividing by $s$ and taking limits gives $3L_P\ge2L_P+L_Q$ and $3L_Q\ge2L_Q+L_P$.
Hence $L_P=L_Q$. Define $L_i:=L_P$.

Let $R:=P+Q$ and $s_m:=3^m(s+1/2)-1/2$.
We have
\[
 R(s)\le3^{-m}R(s_m)=\frac{s_m}{3^m}\frac{R(s_m)}{s_m}\longrightarrow L_i(2s+1),
\]
where the first step iterates $R(3s+1)\ge3R(s)$ using $s_{m+1}=3s_m+1$, the second step factors out $s_m$, and the last step uses $R(s_m)/s_m\to2L_i$.
Positivity of $R$ implies $L_i>0$.

For $w>v>u>0$ and $H\in\{P,Q\}$, concavity gives
\[
 \frac{H(v)-H(u)}{v-u}\ge\frac{H(w)-H(u)}{w-u}\longrightarrow L_i
 \quad\text{as }w\to\infty.
\]
Thus $H(s)/L_i-s$ is nondecreasing and is nonnegative since $H(s)/s\ge L_i$.
The bound on $R$ shows that the two differences sum to at most one.
Taking their limits at infinity gives $c_{ij}$ and $c_{ik}$, respectively, with sum at most one and with the stated bounds.
\end{proof}

\begin{lemma}[Angular constraint over $K$]
\label{lem:convolution_angular}
Let $\lambda,\rho_i$ be as in Lemma~\ref{lem:dot_exponents}.
Then
\[
 \sum_{i=1}^3\arccos\sqrt{\rho_i}\ge\frac\pi2.
\]
\end{lemma}
\begin{proof}
Set $\theta_i:=\arccos\sqrt{\rho_i}\in[0,\pi/2]$.
If some $\rho_i=0$, then $\theta_i=\pi/2$ and the conclusion follows.
Assume $\rho_1,\rho_2,\rho_3>0$.
For each ordered pair $i,j$ of distinct legs take $P,L_i,c_{ij}$ from Lemma~\ref{lem:common_conv_slopes}.
For $r,s,t>0$ we have
\[
 (\frac{g_{ij}(r,s+t)}{g_{ij}(r,s)})^{1/\rho_i}
 =\frac{P((s+t)/r)}{P(s/r)}
 \ge1+\frac{L_i t}{rP(s/r)}
 \ge1+\frac{t}{s+c_{ij}r},
\]
where the first step follows from homogeneity in Lemma~\ref{lem:scaled_convolution}, the second step uses the increment bound and the last step uses the upper bound on $P$.

For $\epsilon>0$ define $r':=(1+\epsilon)r$ and $s':=(1+\epsilon)s$.
We have
\[
 1+\epsilon=\frac{g_{ij}(r',s)}{g_{ij}(r,s)}\frac{g_{ij}(r',s')}{g_{ij}(r',s)}
 \ge(1+\frac{\epsilon r}{r+c_{ji}s})^{\rho_j}
     (1+\frac{\epsilon s}{s+c_{ij}r'})^{\rho_i},
\]
where the first step uses homogeneity and the last step applies the preceding estimate first to $g_{ji}(s,r)=g_{ij}(r,s)$ and then to $g_{ij}(r',s)$.
Take logarithms and divide by $\epsilon$. Letting $\epsilon$ decrease to zero and using $\log(1+x)/x\to1$ as $x\to0$ gives
\[
 1\ge\frac{\rho_i s}{s+c_{ij}r}+\frac{\rho_jr}{r+c_{ji}s}.
\]
Setting $t:=r/s$ and clearing denominators gives, for all $t>0$,
\[
 (1-\rho_j)c_{ij}t^2+(1-\rho_i-\rho_j+c_{ij}c_{ji})t+(1-\rho_i)c_{ji}\ge0.
\]
For $A,C\ge0$ the infimum of $At+C/t$ over $t>0$ is $2\sqrt{AC}$, since the difference is $(\sqrt{At}-\sqrt{C/t})^2$.
It vanishes at $t=\sqrt{C/A}$ when $AC>0$ and tends to zero at an endpoint otherwise.
Dividing the quadratic by $t$ and taking this infimum gives
\[
 0\le 1-\rho_i-\rho_j+c_{ij}c_{ji}+2\sqrt{(1-\rho_i)(1-\rho_j)c_{ij}c_{ji}}
 =(\sqrt{c_{ij}c_{ji}}+\sqrt{(1-\rho_i)(1-\rho_j)})^2-\rho_i\rho_j.
\]
Taking square roots and using the cosine addition formula yields
\[
 \sqrt{c_{ij}c_{ji}}\ge\sqrt{\rho_i\rho_j}-\sqrt{(1-\rho_i)(1-\rho_j)}=\cos(\theta_i+\theta_j).
\]

For $x_1,x_2,x_3\ge0$ we have
\[
 2\sum_{i<j}\cos(\theta_i+\theta_j)x_ix_j
 \le 2\sum_{i<j}\sqrt{c_{ij}c_{ji}}x_ix_j
 \le\sum_{i<j}(c_{ij}x_i^2+c_{ji}x_j^2)\le\sum_i x_i^2,
\]
where the first step uses the pairwise bound, the second step uses the arithmetic--geometric mean inequality, and the last step uses $\sum_{j\ne i}c_{ij}\le1$ from Lemma~\ref{lem:common_conv_slopes}.
Suppose $S:=\sum_i\theta_i<\pi/2$ and choose $x_i:=\cos\theta_i$.
For distinct $i,j,k$ we have
\begin{align*}
 \cos(\theta_i+\theta_j)x_j+\cos(\theta_i+\theta_k)x_k
 &=x_i+\tfrac12\cos(S+\theta_j-\theta_k)+\tfrac12\cos(S-\theta_j+\theta_k)\\
 &=x_i+\cos S\cos(\theta_j-\theta_k)>x_i,
\end{align*}
where the first two steps use the cosine addition formulas and the last step uses $|\theta_j-\theta_k|\le S<\pi/2$.
Multiplying by $x_i>0$ and summing over $i$ contradicts the preceding quadratic bound.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[>=stealth,line join=round]
  \begin{scope}[scale=.70,font=\footnotesize,every node/.style={inner sep=1pt}]
    \begin{scope}[shift={(.45,2.02)}]
      \coordinate (P) at (0,0);
      \coordinate (Q) at (.725,2.807913);
      \coordinate (R) at (5.8,0);
      \draw[tensorGreen] (.72,0) arc[start angle=0,end angle=75.52249,radius=.72];
      \draw[tensorOrange] (Q) ++(-104.47751:.72) arc[start angle=-104.47751,end angle=-28.95502,radius=.72];
      \draw[tensorBlue] (R) ++(151.04498:1.08) arc[start angle=151.04498,end angle=180,radius=1.08];
      \node at (1.03,.68) {$2\theta_2$};
      \node at (1.30,1.84) {$2\theta_3$};
      \node at (4.01,.42) {$2\theta_1$};
      \draw[->,tensorBlue,line width=1.1pt] (P)--(Q) node[midway,left=2pt,black] {$u$};
      \draw[->,tensorGreen,line width=1.1pt] (Q)--(R) node[midway,above right,black] {$v$};
      \draw[->,tensorOrange,line width=1.1pt] (R)--(P) node[midway,below=1pt,black] {$w$};
      \node[anchor=east] at (5.98,2.57) {$C=1$};
    \end{scope}
    \node at (3.35,1.04) {$C=2/3$};
    \draw[->,tensorBlue,line width=1.1pt] (.45,.53)--(2.38333,.53) node[midway,above,black] {$u$};
    \draw[->,tensorGreen,line width=1.1pt] (2.38333,.53)--(6.25,.53) node[pos=.74,above,black] {$v$};
    \draw[->,tensorOrange,line width=1.1pt] (6.25,.30)--(.45,.30) node[midway,below=1pt,black] {$w=u+v$};
  \end{scope}
  \begin{axis}[tensor axis,at={(6.15cm,.63cm)},anchor=south west,
      width=.315\linewidth,height=.196\linewidth,
      xmin=0,xmax=1,ymin=2.98,ymax=3.14,xlabel={$C$},
      xtick={0,.33333333,.66666667,1},xticklabels={$0$,$1/3$,$2/3$,$1$},
      ytick={3,3.05,3.10,3.125},yticklabels={$3$,$3.05$,$3.10$,$25/8$}]
    \addplot[tensor line,tensorBlue,domain=0:.66666667,samples=41,mark repeat=3] {3};
    \addplot[tensor line,tensorGreen,domain=.66666667:1,samples=101,mark phase=11,mark repeat=15]
      {3+(3*x-2)^2/(8*x)};
    \draw[red,line width=.86pt,dash pattern=on 3.2pt off 1.4pt]
      (axis cs:.66666667,2.98)--(axis cs:.66666667,3.036);
    \node[red,font=\footnotesize] at (axis cs:.66666667,3.051) {$C_0$};
    \node[star,star points=5,star point ratio=2.618034,minimum size=8.6pt,
          inner sep=0pt,outer sep=0pt,fill=red,draw=red,line join=round,line width=.6pt]
          at (axis cs:.66666667,3) {};
    \node[fill=white,inner sep=1pt,font=\footnotesize] at (axis cs:.365,3.088) {$3+\dfrac{(3C-2)^2}{8C}$};
    \draw[->,tensorGreen] (axis cs:.66,3.088)--(axis cs:.879,3.064);
  \end{axis}
\end{tikzpicture}
\caption{Angular constraint and optimization in Lemmas~\ref{lem:convolution_angular} and~\ref{lem:angular_optimization} for $A=2$ and $B=1$.
  When $\sum_i\theta_i=\pi/2$, the doubled angles sum to $\pi$. At $C_0=AB/(A+B)=2/3$ (red star), the triangle flattens as $w=u+v$.
  Theorem~\ref{thm:main_formal_1} gives $\omega_F(2,1,C)=3$ for $0\le C\le C_0$ and $\omega_F(2,1,1)\le25/8$.}
\label{fig:angular_optimization}
\end{figure}

\begin{lemma}[Optimization of the angular constraint]
\label{lem:angular_optimization}
Let $A\ge B\ge C\ge0$ and $0\le \rho_1,\rho_2,\rho_3\le1$ with $\sum_{i=1}^3\arccos\sqrt{\rho_i}\ge\pi/2$.
Then $A\rho_1+B\rho_2+C\rho_3$ is at most the upper bound in Eq.~\eqref{eq:all_field_rectangular_bound}.
\end{lemma}
\begin{proof}
Define $\theta_i:=\arccos\sqrt{\rho_i}$ and $S:=\sum_i\theta_i$.
Replacing each $\theta_i$ by $\pi\theta_i/(2S)$ makes the sum $\pi/2$ and can only increase the objective, since $\rho_i=\cos^2\theta_i$ and $S\ge\pi/2$.
It therefore suffices to treat angles of sum $\pi/2$.
Define $\beta_i:=2\theta_i$, so $\sum_i\beta_i=\pi$ and $\rho_i=(1+\cos\beta_i)/2$.

For $A,B,C>0$ let $u:=\sqrt{BC/A}$, $v:=\sqrt{AC/B}$ and $w:=\sqrt{AB/C}$.
The three unit vectors
\[
 e_1:=(1,0),\qquad e_2:=(-\cos\beta_3,\sin\beta_3),\qquad e_3:=(-\cos\beta_2,-\sin\beta_2)
\]
satisfy $e_j\cdot e_k=-\cos\beta_i$ for distinct $i,j,k$.
Indeed, $e_2\cdot e_3=\cos(\beta_2+\beta_3)=-\cos\beta_1$, and the other two identities follow from the first coordinates.
We have
\begin{align*}
 0&\le\|ue_1+ve_2+we_3\|^2\\
 &=BC/A+AC/B+AB/C-2(A\cos\beta_1+B\cos\beta_2+C\cos\beta_3),
\end{align*}
where the first step uses nonnegativity of the squared norm and the last step uses $vw=A$, $uw=B$, $uv=C$ and the three inner products.
Substituting $\cos\beta_i=2\rho_i-1$ and rearranging gives
\[
 A\rho_1+B\rho_2+C\rho_3\le\frac{A+B+C}{2}+\frac{AB/C+AC/B+BC/A}{4}
 =\frac{(AB+BC+CA)^2}{4ABC}.
\]
If $B>0$ and $0\le C\le C_0:=AB/(A+B)$, then $0<C_0\le B$ and $C_0(A+B)=AB$.
Increasing $C$ to $C_0$ can only increase the objective, and the last expression at $C_0$ equals $(2AB)^2/(4ABC_0)=A+B$.
If $B=0$, then $C=0$ and $A\rho_1\le A$.
\end{proof}

%% file: _3_app.tex
\section*{Acknowledgement and AI Disclosure}
The author began this project in 2019 while at the Institute for Advanced Study in Princeton. The project made significant progress beginning in September 2025 with assistance from Google Gemini 3.1 Pro, and the first draft was completed around February 2026. That version was based entirely on the framework of~\cite{wxxz24}. Google Gemini 3.1 Pro assisted with editing the prose, exploring proof ideas for upper and lower bounds, and developing implementations based on the MATLAB codebase of~\cite{wxxz24}.

For the second version, the author used ChatGPT Codex 6.0 to assist in developing a rectangular extension of the constructions of OpenAI~\cite{o26a,o26} and Zuiddam~\cite{z26}, implementing a search over conditional laws and an independent numerical checker, and revising the manuscript. The second version was completed on October 11, 2026.

This is the third version of the paper. For this third version, the author used ChatGPT Codex 6.0. We obtain $\alpha \geq 1/2$, $\widetilde{\alpha} \geq 2/3$. We also obtain general formulas for $\omega(a,b,c)$, such as the one in Theorem~\ref{thm:main_informal_1}. This version is mainly built on techniques from~\cite{u26_v1}. The idea of improving the result of~\cite{u26_v1} to obtain Theorem~\ref{thm:main_informal_1} came from the human author. The results in Theorems~\ref{thm:main_informal_1}, Theorem~\ref{thm:main_informal_2}, Theorem~\ref{thm:main_informal_3} and Theorem~\ref{thm:main_informal_4} and Table~\ref{tab:main} were all obtained by October 12, 2026. The author also used AI tools to draw the figures in this paper. All of the proofs have been carefully rewritten by the author. All of the proofs have been verified by the author and different AI models. The author takes full responsibility for the correctness of the results in this paper.

\section*{Independent and Concurrent Work}
After the author completed this draft. The author became aware that Uznanski also knows how to improve the bound in its first version (see \cite{u26_v2}). In particular the general bound $\omega(a,b,c)$ obtained by Uznanski \cite{u26_v1} is 
\begin{align}\label{eq:app_1}
\omega(a,b,c)\le
\begin{cases}
a+b, & b\ge 2c,\\
a+b+\frac{(2c-b)^2}{4(a+c-b)}, & b<2c.
\end{cases}
\end{align} 
Uznanski could improve the above bound~\eqref{eq:app_1} for $\omega(a,b,c)$ like Eq.~\eqref{eq:all_field_rectangular_bound_informal} in our Theorem~\ref{thm:main_informal_1}. However, it applies only to fields of characteristic zero. Our Theorem~\ref{thm:main_informal_1} is more general than it.

\section*{Implication to Other Papers}

There are three major motivations for the author to improve the rectangular matrix multiplication algorithms. One is improving the running time for weakly LP \cite{s26_lp_1,s26_lp_2}, the second is improving the running time for weakly SDP \cite{sz26_sdp_1}, the third is coming up a strongly polynomial time algorithm to solve linear programming and then further optimize the running time for it.

After the author obtained the rectangular matrix multiplication result in this paper. Inspired by $\omega(1,2,1)=3+1/8$ (see Table~\ref{tab:main}), the author of this paper and Ruizhe Zhang have a strong belief that, the SDP algorithm for $m=n$ case could be improved to some running time between $[3+1/8 , 3+1/2]$, which leads to this paper  \cite{sz26_sdp_2}.

The major reason for the author to generalize rectangular matrix multiplication to more general field, is that, the author needs rectangular matrix multiplication to be used for coming up a strongly polynomial time algorithm for LP, and other graph problems such as bipartite matching, max-flow~\cite{sy26_rand,sy26_det}.